\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The cost of predicting one word},
pdfsubject={Sharp autoregressive regret for position-free causal attention}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\T}{\mathsf T}

\newcommand{\ud}{\mathrm{d}}

\begin{document}

\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The cost of predicting one word\par}
\vspace{.55em}
{\large Sharp autoregressive regret for position-free causal attention\par}
\vspace{.5em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 2 January 2027}
\end{center}

\begin{abstract}
How much extra log loss must a learner pay to compete with a causal network chosen after the entire word is known? With a fixed alphabet, bounded norms and bounded total residual time, we give a deterministic learner with $O(\log^3 n)$ regret against all finite widths and depths of a position-free softmax class. It uses rational forecasts and $n^{O(\log n)}$ bit operations. For sufficiently large fixed bounds the rate is sharp on binary words at three layers, whereas one layer costs $\Theta(\log^2 n)$. On four symbols one layer already attains the cubic logarithm. All lower bounds use uniform attention. The learner covers short transition curves and bets on deviations from them. For the binary converse, two nested averages make a two-dimensional set of frequency observations possible. A controlled perturbation of the log odds transmits information through the resulting trajectory. With separate inputs and labels, or with one suitably chosen binary position signal, even two identical updates force regret above every power of $\log n$. A fixed-period clock preserves the upper bound. With bounded lookups and uniform attention we also locate a $\log\log n$ scale of local gains for retaining polylogarithmic regret.
\end{abstract}
\section{When the observation is also the answer}
A learner forecasts the next symbol of a sequence, pays log loss and observes the symbol. The forecast is scored against the best network selected after the entire word is known. No distributional assumption is made about the word. How much worse must the learner do?

When inputs and labels are separate, a stream of features can expose a predictor to a rich design at no cost to the comparator. In next-symbol prediction, each move through the design must itself be explained by the probabilities the comparator assigned. A rare trajectory could still be exceptionally well fit by some model chosen precisely for that word. The upper bound has to account for all those choices simultaneously.

\smallhead{How to predict.}
Group readers by a short deterministic curve of transition probabilities. Readers in the same group still respond differently to fluctuations. A pathwise variation estimate lets us control all of them by partial sums of common observable quantities. We first use this estimate to bound the sum of maximum likelihoods. Then we construct a sequential learner directly. It mixes rational transition models and bets on count and transition deviations. The computation is quasi-polynomial and remains expensive.

\smallhead{How to make prediction hard.}
On a binary alphabet one layer sees only the current bit and its empirical frequency. Two successive averages of nonlinear features add two coordinates. In logarithmic time the three resulting variables can follow a trajectory on a torus. Returns to a small section provide many distinguishable values in each of two directions. A small perturbation of one logit encodes an independent choice at each visit. The decoder must subtract the baseline at the observed frequencies because the perturbation changes the trajectory itself. The proof works with independent auxiliary bits and charges their divergence to the comparator. It requires no assumption that typical words of a trained network trace such an orbit.

\section{Model and statement}
Fix $m\ge2$, $T>0$ and $M_0\ge1$. In a word $x_1,\ldots,x_{n+1}\in[m]$, the first symbol is given. At row $i$ the model observes through $x_i$ and assigns probabilities to $x_{i+1}$. Its initial hidden vectors are $z_i^0=e_{x_i}\in\R^w$. In each layer suppress its index and use
\begin{align}
 H_i &= \frac{\sum_{j\le i}\exp(z_i^\T Q z_j)D z_j}
                  {\sum_{j\le i}\exp(z_i^\T Q z_j)}, \label{e:head}\\
 z_i^+&=z_i+h\tanh(B_{\rm loc} z_i+C H_i+b).\label{e:layer}
\end{align}
The forecast is $\operatorname{softmax}(U z_i^{\rm final})$. Coefficients may differ by layer, with $h\ge0$ and $\sum h\le T$. The lookup entries and biases have magnitude at most $M_0$. The sum of absolute entries of $Q$ is at most $M_0$. Other maps have maximum absolute row sum at most $M_0$. There are no supplied positions, local windows or normalization layers. Each network has finite width and depth. Neither is bounded across the class $\mathcal F$. Write $\mathcal F_j$ for at most $j$ layers. All logarithms are natural.

For a sequential probability assignment $\widehat P$ let $\widehat P(x_{2:n+1}\mid x_1)$ denote the product of its forecasts along the word. Define
\[
 R_n(\mathcal F)=\inf_{\widehat P}\sup_{x_{1:n+1}}
 \log\frac{\sup_{f\in\mathcal F}p_f(x_{2:n+1}\mid x_1)}
 {\widehat P(x_{2:n+1}\mid x_1)}.
\]
The learner knows $n$ and can be any sequential assignment. Its computation is unrestricted.

\begin{theorem}\label{t:main}
For all fixed bounds above and all $n\ge2$,
\[
 R_n(\mathcal F)\le C_{m,M_0,T}\log^3(2n).
\]
For every fixed $m\ge4$ and $T>0$ there is a finite $M_*(m,T)$ such that for $M_0\ge M_*$,
\[
 R_n(\mathcal F_1)\asymp R_n(\mathcal F)\asymp \log^3 n
 \quad\text{in order as }n\to\infty.
\]
For $m=2$ and sufficiently large fixed $M_0$,
$R_n(\mathcal F_1)=\Theta(\log^2 n)$.
For every fixed $m\ge2$, $T>0$ and sufficiently large fixed $M_0$,
\[
 R_n(\mathcal F_3)=\Theta((\log n)^3).
\]
All lower bounds use $Q=0$.
\end{theorem}

The upper bound allows even the depth and width to depend on the observed word. Theorem~\ref{th:bet45} gives an explicit algorithm. For the converse we first show how to encode a message on a product alphabet. Section~\ref{sec:four} reduces the one-layer construction to four symbols. Section~\ref{sec:binary} handles binary words with one layer. Section~\ref{sec:jet} proves the binary three-layer lower bound. The large parameter budgets allow substantial nonlinear feedback.

\smallhead{Comparison with separate labels.}
In the companion analysis \cite{prev}, the same reader at row $i$ predicts a separate $y_i$ and does not see earlier labels in its hidden states. The learner sees all past labels. With $x$ and $y$ free, the logarithm of one plus minimax regret at depth two has order $(\log n)^{(m-1)/(2m-1)}$. Even two identical uniform updates suffice for that lower bound. Thus the autoregressive restriction changes the rate from superpolynomial in $\log n$ to at most cubic in $\log n$, despite allowing every depth here. Section~\ref{sec:signal} proves the separation directly on a single known binary design. The exact general-alphabet comparison uses the companion theorem. At one layer the two protocols already differ for every fixed $m\ge4$ at sufficiently large budgets. All parts of Theorem~\ref{t:main} are proved below independently. The result concerns the overhead of competing with a class, with no guarantee of small absolute loss.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Information at each prediction & Depth & Cumulative regret\\
\midrule
Binary word & 1 & $\Theta(\log^2 n)$\\
Binary word & 2 & between quadratic and cubic in $\log n$\\
Binary word & 3 or more & $\Theta(\log^3 n)$\\
Word on $m\ge4$ symbols & 1 or more & $\Theta(\log^3 n)$\\
Word plus fixed periodic clock & arbitrary & $O(\log^3 n)$\\
Word plus a designed binary signal & 2 & $\ge\exp(c(\log n)^{1/3})$\\
Separate binary inputs and labels & 2 & $\exp(\Theta((\log n)^{1/3}))$ \cite{prev}\\
\bottomrule
\end{tabular}
\end{center}
\noindent The table uses sufficiently large fixed bounds and permits growing width. Each depth denotes a maximum. The periodic clock has fixed period independent of $n$.

\section{A local reduction}\label{sec:reduce}
For fixed initial information, let $\mathcal P$ be any class of strictly positive joint laws on a finite set of future strings. Write
\[
 S(\mathcal P)=\sum_w\sup_{p\in\mathcal P}p(w).
\]
The minimax log ratio to this class is $\log S(\mathcal P)$ by Shtarkov's identity \cite{sh,wgs}. Normalizing the pointwise supremum attains the ratio and any smaller bound fails by summation. The resulting law can always be factored into sequential forecasts.

Fix $P$ old inputs and the next symbol $X_1=x_{P+1}$. A block scores $b$ successive forecasts for $X_2,\ldots,X_{b+1}$ where $X_i=x_{P+i}$. Put $t_i=i/P$ and take $1\le b\le\delta P$ for a small constant $\delta$ chosen later. The old hidden states depend on the reader but are frozen within this block.

\begin{proposition}\label{prop:block}
Uniformly in the prefix and $X_1$, the conditional class of block laws satisfies
\[
 \log S\le C\log^2(2P).
\]
\end{proposition}

The proposition implies the upper bound of Theorem~\ref{t:main}. Use uniform forecasts for an initial constant number of rows, until $P\ge2/\delta$. Then repeatedly use the local normalized maximum likelihood distribution on $\lfloor\delta P\rfloor$ rows or the remaining shorter block. At the boundary the final outcome is the next known current symbol. Increasing $P$ by the number of forecasts causes geometric growth. The sum of the local log ratios bounds the ratio to any one reader and there are $O(\log(2n))$ blocks.

\smallhead{Strategy for the proposition.}
We will group readers by a transition matrix depending analytically on local time, with an accuracy of $P^{-2}$. A group has one reference law, a time-inhomogeneous Markov chain. Conditional probabilities of the readers can differ from the reference by order $P^{-1/2}$ on typical trajectories. Summing such an error in absolute value would be too expensive. We obtain a decomposition with bounded variation which permits simultaneous control by martingale partial sums. All constants below depend only on the fixed model bounds and alphabet. A constant denoted $C$ can increase between appearances.

\section{From a reader to an analytic transition curve}\label{sec:curve}
All vector norms on hidden spaces are sup norms, and multilinear operator norms correspond to these norms. Constants in estimates involving only $m$ can absorb fixed norm conversions. A real hidden state has norm at most $M_0+T$. Every real transition probability is at least a constant $\lambda>0$ by the logit bound. For a stochastic matrix $A$ with entries at least $\lambda$ write $\pi(A)$ for its invariant probability row. This map is uniformly analytic in a fixed complex neighborhood of these real matrices. Indeed
\[
 \pi(A)=\rho(I-A+\mathbf 1\rho)^{-1}
\]
for $\rho$ the uniform probability row. The inverse exists by positivity and simplicity of the eigenvalue one. Compactness gives the neighborhood, also for the formula off the stochastic subspace.

\subsection{Building a trajectory}
Given a candidate row density $\nu(t)$ on new tokens, define hypothetical states $Z_x(t)$ for every possible current symbol $x$ at local time $t$. Start at $e_x$. At a layer put
\[
 F(z,v)=\exp(z^\T Qv)(1,Dv),\qquad
 O(z)=P^{-1}\sum_{u=1}^P F(z,z_u),
\]
where $z_u$ are the actual old states at that layer. The first coordinate of the joint output is the denominator. Form
\begin{equation}\label{e:det}
 J_\nu(z,t)=O(z)+\int_0^t\sum_{c=1}^m
       \nu_c(s)F(z,Z_c(s))\,\ud s .
\end{equation}
With $z=Z_x(t)$ divide the vector coordinates by the first coordinate and use the result in \eqref{e:layer}. At the end let $a_\nu(t)$ be the matrix of forecast rows from these final states. This construction differs from using the same averaged state in all layers. It integrates a separate collection of earlier states at the input of each layer.

\begin{lemma}\label{l:analytic}
For each reader and old prefix there is a pair $(a,\nu)$ of bounded analytic functions on a complex disk $|t|<r$ of fixed radius, real on the real segment, satisfying
\[
 a=a_\nu,\qquad \nu(t)=\pi(a(t)).
\]
On $[0,r/2]$, the matrices have entries at least $\lambda$ and all the hidden trajectories have uniformly bounded first derivatives. These assertions hold across every finite depth.
\end{lemma}
\begin{proof}
At time zero the calculation uses just the old sources. Let $\nu_0=\pi(a_\nu(0))$, which is independent of the supplied density. Work in the closed ball of continuous functions on $|t|\le r$, holomorphic in the interior, of sup distance at most one from $\nu_0$. Integrate along the segment to $t$. In a fixed neighborhood of real bounded hidden states, $F$ and its first two derivatives are bounded uniformly as operators, by the assumed absolute sum bounds. The old denominator at a real bounded query is bounded below by a fixed positive number. Hence a small perturbation in the query and an $O(r)$ new contribution in \eqref{e:det} allow analytic division with bounded derivatives. The arguments of $\tanh$ remain near a compact real interval with a common disk free of poles. Softmax at the final state has the same local regularity.

For precision, let $d_j$ bound the deviation of layer $j$ from its value at $t=0$, uniformly over the ball and symbols. While the deviations are in these neighborhoods, $d_0=0$ and
\[
 d_{j+1}\le(1+C h_j)d_j+C h_j r.
\]
This follows by bounding the new integral by $Cr$ and using Lipschitz dependence of the old term on the query. Iteration gives $d_j\le C_T r$, closing the induction for small enough $r$. For two candidate densities the analogous state differences satisfy
\[
 e_{j+1}\le (1+C h_j)e_j+C h_j r\nm{\nu-\widetilde\nu}_\infty .
\]
Indeed only the integral sees the changed density and the changed local source states, while the old sources coincide. Thus $\nu\mapsto\pi(a_\nu)$ maps the ball into itself and has Lipschitz constant $O_T(r)<1$ after shrinking $r$. The fixed point is real on the real axis by conjugation symmetry. For nonnegative real time it is a probability density at each time, since real forecast matrices are positive stochastic. The real hidden bound follows directly from the update. Cauchy's estimate gives the derivative bound on the smaller segment.
\end{proof}

\subsection{A finite number of curves}
Fix $\delta\le r/4$. Expand $a(t)$ entrywise at zero in powers of $t/r$ and keep $C\log(2P)$ coefficients. Each coefficient is uniformly bounded by Cauchy's estimate. The tail is $O(P^{-3})$ with a suitable constant. Round the coefficients to a mesh $P^{-3}$, grouping readers with the same rounded list. There are at most $\exp(C\log^2(2P))$ groups, since $m$ is fixed. In each nonempty group choose the \emph{exact deterministic curve} $g$ of one member. Throughout the block
\begin{equation}\label{e:near}
 \sup_t \nm{a(t)-g(t)}_\infty+
 \sup_t\nm{\nu(t)-\pi(g(t))}_\infty\le C P^{-2}
\end{equation}
for every member. We use the reference law $G$ that sends $X_i$ to $X_{i+1}$ with matrix $g(t_i)$. Its initial $X_1$ is prescribed. The construction does not assume that $G$ itself is a network forecast law.

\section{Uniform pathwise comparison}\label{sec:bv}
Fix a group, a member $f$ and an arbitrary realized string. Define the count discrepancies and their maximum by
\begin{equation}\label{e:E}
 E_{ic}=\sum_{v=1}^i\ind_{\{X_v=c\}}-P\int_0^{t_i}\pi_c(g(s))\,\ud s,\qquad
 D_*=\max_{i\le b,c}|E_{ic}|.
\end{equation}
For a sequence of vectors or operators use
\[
 \nm u_{\rm BV}=\nm{u_1}+\sum_{i=1}^{b-1}\nm{u_{i+1}-u_i}.
\]
This norm controls the maximum and is submultiplicative under compatible products. For a sequence of functions it can be taken in the sup norm of the function and its first derivatives on a common compact real domain.

Use actual sources through each row, including the actual self source. At row $i$ let $Z_{i,x}^{\rm act}$ be the state of a query started at symbol $x$ and passed through these fixed sources at every layer. With $x=X_i$ this is the actual hidden state. Write $p_{i,xy}$ for the resulting hypothetical transition probabilities. For $x\ne X_i$ this definition holds the sources fixed even at the current row.

\begin{lemma}[Count discrepancy and a smoother remainder]\label{l:bv}
For every string and member of the group there are scalar coefficients such that
\begin{equation}\label{e:decomp}
 p_{i,xy}-g_{xy}(t_i)
  =P^{-1}\sum_c A_{i,c}^{xy} E_{ic}+R_i^{xy}+e_i^{xy},
\end{equation}
where
\[
 \max_{c,x,y}\nm{A_{\cdot,c}^{xy}}_{\rm BV}\le C,\qquad
 \max_{x,y}\nm{R^{xy}}_{\rm BV}\le C(1+D_*)/P,\qquad
 \max_{i,x,y}|e_i^{xy}|\le C P^{-2}.
\]
No predictability of the coefficients is required.
\end{lemma}

\begin{proof}
First use the member's own density $\nu$ in \eqref{e:E}, denoting the result by $E^f$, with maximum $D_f$. We prove a version of \eqref{e:decomp} for the difference of the actual hypothetical state and $Z_x(t_i)$ at each layer, with vector coefficients, no $e$ term and bounds $K_j$ and $K_j(1+D_f)/P$. All estimates use the maximum over the fixed set of symbols. In particular this implies a sup bound $C K_j(1+D_f)/P$ for the state difference.

\smallhead{Variation without approximation.}
For a layer the actual head input pair as a function of a free query is
\[
 J_i(z)=O(z)+P^{-1}\sum_{v\le i}F(z,Z_{v,X_v}^{\rm act}).
\]
Its increments in the $C^1$ norm in $z$ are at most $C/P$, and its first two query derivatives are uniformly bounded. This uses a real state box where $F$ is smooth and the old contribution keeps the denominator positive. The deterministic pair $J_\nu(z,t_i)$ has the same bounds. Consequently the maximum adjacent increment of $Z_{i,x}^{\rm act}$ at successive layers is bounded by
\[
 u_{j+1}\le (1+C h_j)u_j+C h_j/P,\qquad u_0=0.
\]
Thus both actual and deterministic hypothetical states have increments $O_T(1/P)$. All the smooth row operations on these sequences have bounded variation with a uniform constant. In particular, for arguments on the line segments between actual and deterministic values, the first derivatives used in a mean value integral have bounded variation. For a quotient, interpolate the numerator and denominator together, keeping the denominator bounded below.

\smallhead{Changing the local sources.}
At a common free query replace the states inside the actual local sum by $Z_{X_v}(t_v)$. The difference of sums is a sequence of partial sums whose BV norm in $C^1$ of the query is at most
\[
 C(b/P)\,K_j(1+D_f)/P.
\]
Each summand before the $1/P$ factor has $C^1$ norm at most $C$ times the source perturbation by the bounded mixed derivative. This contribution is entirely a remainder.

\smallhead{Changing the occupancy measure.}
Put $F_{c,v}(z)=F(z,Z_c(t_v))$. By exact summation by parts the remaining difference from \eqref{e:det} is
\begin{equation}\label{e:abel}
 \frac1P\sum_c F_{c,i}(z)E^f_{ic}
 -\frac1P\sum_c\sum_{v<i}\big(F_{c,v+1}(z)-F_{c,v}(z)\big)E^f_{vc}
 +\mathcal E_i(z).
\end{equation}
Here $\mathcal E$ is the error of replacing $F(z,Z_c(s))$ by the right endpoint value in each cell of length $1/P$ in the integral against $\nu_c$. Its BV norm in $C^1$ is at most $Cb/P^2$ by Lemma~\ref{l:analytic}. The second term is a partial sum of increments bounded by $CD_f/P^2$ in the same norm, hence is a remainder. The coefficient functions in the first term have bounded BV norm in $C^1$. Evaluating all these functions at a deterministic query $Z_x(t_i)$ preserves these estimates up to a constant, by the variation bound for the query.

\smallhead{Changing the query and finishing the induction.}
It remains to compare $J_i(Z_{i,x}^{\rm act})$ with $J_i(Z_x(t_i))$. This is a bounded-BV linear operator applied to the state difference, by integrating the query derivative along the connecting segment. Its variation bound follows from the $O(1/P)$ increments of $J_i$ in $C^1$, the bounded second derivative and the state increment estimates. Likewise the difference of the two nonlinear increments in \eqref{e:layer} before multiplication by $h_j$ is a bounded-BV linear operator on the joint differences of the states and head input pairs. All products with these operators preserve the two forms in the decomposition. The preceding estimates thus give
\[
 K_{j+1}\le (1+C h_j)K_j+C h_j,\qquad K_0=0.
\]
Iteration gives a uniform bound. The final readout and softmax act once, with uniformly bounded first two derivatives. This proves the claimed form for $p_{i,xy}-a_{xy}(t_i)$. By \eqref{e:near}, $\max_{i,c}|E^f_{ic}-E_{ic}|\le C/P$ and $\sup_t|a_{xy}(t)-g_{xy}(t)|\le C/P^2$. These changes fit in $e$, and $1+D_f\le C(1+D_*)$.
\end{proof}

\section{Controlling all exceptions at once}
Under $G$ define
\begin{align*}
 Z_i^{xy}&=\ind_{\{X_i=x\}}
       \left(\frac{\ind_{\{X_{i+1}=y\}}}{g_{xy}(t_i)}-1\right),\\
 U_*&=\max_{j,x,y}\left|\sum_{i=1}^j Z_i^{xy}\right|,\qquad
 V_*=\max_{j,x,y,c}\left|\sum_{i=1}^j E_{ic}Z_i^{xy}\right|
\end{align*}
with $1\le j\le b$. These $Z_i^{xy}$ are bounded martingale differences given the inputs through $i$, independent of any reader index. The factor $E_{ic}$ is known before $X_{i+1}$ arrives.

\begin{lemma}\label{l:tail}
For $u\ge1$, outside a set of $G$-probability at most $C e^{-c u}$,
\[
 D_*+U_*\le C\sqrt{bu},\qquad V_*\le Cbu .
\]
\end{lemma}
\begin{proof}
The maximum for $U_*$ follows from the maximal Azuma inequality and a union bound over a fixed number of coordinates. To control counts, for each $c$ solve
\[
 (I-g(t))w(t)=\mathbf e_c-\mathbf1\pi_c(g(t)),\qquad
 \pi(g(t))w(t)=0 .
\]
Use the inverse of $I-g+\mathbf1\pi(g)$ on the right side. Both $w$ and its derivative are bounded by positivity, compactness and Lemma~\ref{l:analytic}. Thus
\[
 \ind_{\{X_i=c\}}-\pi_c(g(t_i))
 =w(t_i)_{X_i}-w(t_i)_{X_{i+1}}
   +w(t_i)_{X_{i+1}}-(g(t_i)w(t_i))_{X_i}.
\]
The first difference sums to a boundary term plus bounded total time variation. The second is a bounded martingale difference. Replacing the stationary sum by the integral in \eqref{e:E} costs $O(b/P)$ by the derivative bound. Another maximal estimate proves the claim for $D_*$. For the last statistic stop the sums before the first row where the discrepancy exceeds $C\sqrt{bu}$. The stopped increments are bounded by a constant times $\sqrt{bu}$, and the same inequality at threshold $C' b u$ gives the stated tail. More explicitly multiply $E_{ic}Z_i^{xy}$ by $\ind_{\{\max_{v\le i,a}|E_{va}|\le C\sqrt{bu}\}}$. This indicator and $E_{ic}$ are known before observing $X_{i+1}$. On $D_*\le C\sqrt{bu}$ all partial sums agree with the unstopped sums.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:block}]
For a realized string $w$ and every member $f$ of this group, $\log v\le v-1$ and the zero row sums of $p_i-g(t_i)$ give
\[
 \log\frac{p_f(w)}{G(w)}
 \le \sum_{i,x,y} Z_i^{xy}\big(p_{i,xy}-g_{xy}(t_i)\big).
\]
For any scalar sequences $\alpha_i,d_i$, summation by parts bounds $|\sum_i\alpha_i d_i|$ by $2\nm{\alpha}_{\rm BV}\max_j|\sum_{i\le j}d_i|$. This holds pathwise. Apply it to the first two terms of Lemma~\ref{l:bv} and bound the last term absolutely. Simultaneously for the whole group,
\[
 \sup_f\log\frac{p_f(w)}{G(w)}
 \le C\frac{V_*+(1+D_*)U_*}{P}+Cb/P^2 .
\]
Consequently this supremum exceeds $C_1(b/P)u$ with probability at most $C_2 e^{-cu}$ for $u\ge1$. Constants have been uniform for $b/P\le\min(1,r/4)$. Choose $\delta$ further so that $C_1\delta<c/2$. Integrating the exponential tail, or summing it over integer levels, gives
\[
 \sum_w\sup_{f\ {\rm in\ group}}p_f(w)
 =\E_G\left[\exp\left(\sup_{f\ {\rm in\ group}}\log(p_f/G)\right)\right]\le C .
\]
Indeed, writing $Y=\sup_{f\ {\rm in\ group}}\log(p_f/G)$ and $\alpha=C_1 b/P$, the expectation is bounded by $e^\alpha+C_2\sum_{j\ge1}\exp((j+1)\alpha-cj)$, uniformly finite for $\alpha<c/2$.
This is why a probability bound for a single reader would have been insufficient. Sum over the at most $\exp(C\log^2(2P))$ groups. This proves the proposition.
\end{proof}

\section{A deterministic learner with quasi-polynomial cost}\label{sec:bet45}

The normalized likelihood argument can be implemented differently. We enumerate rational transition curves and modify each by a finite list of bets on the same partial sums as in the proof. This avoids finding a network in a group or summing over its possible future words. The coefficients of the variation decomposition can depend on the realized path. We never need to learn them.

\begin{theorem}\label{th:bet45}
For fixed $m$ there is one deterministic learner, given $n$ and the alphabet, using $n^{O_m(\log(2n))}$ bit operations in total, with rational forecasts. For $A=2+M_0+T$ its regret against the stated class satisfies
\[
 R_n^{\rm alg}\le \exp\!\big(C_m(A^3+T A^5)\big)\log^3(2n).
\]
\end{theorem}

\begin{proof}
\smallhead{Candidate chains.}
First use the block scheme of Section~\ref{sec:reduce} for a sufficiently small dyadic $\delta$, to be removed as an input below. For $P\ge2/\delta$, enumerate polynomials in $i/b$ of degree at most $\lceil8\log_2(2P)\rceil$ for each row's first $m-1$ probabilities. Use all coefficients in $[-P,P]\cap P^{-5}\mathbb Z$. Complete each row to sum to one, retaining lists whose entries at all $b$ times are at least $1/P$. Include the uniform chain as a fallback. There are $\exp(O_m(\log^2(2P)))$ lists. Write $g_i$ for a retained transition matrix at time $i$, and $G$ for its chain law.

For each reader there is a list satisfying
$\max_i\nm{g_i-a(t_i)}_\infty\le C_m P^{-2}$ and $\min_{i,x,y}g_{i,xy}\ge\lambda/2$ once $\delta$ is sufficiently small. Indeed expand $a((b/P)s)$ at $s=0$. Its coefficients are bounded by a common constant times $4^{-j}$ for degree $j$ since $\delta\le r/4$. The truncation and rounding errors are $O(P^{-3})$, and $P$ can be forced sufficiently large by reducing $\delta$. For this list $g$ has bounded variation by the curve derivative bound and the sum of the rounding errors. No regularity is required of the other lists.

\smallhead{Discrete centering.}
For each chain use $Z_i^{xy},U_*,V_*,D_*$ as above with $g_i$ and
\[
 E_{ic}=\sum_{v\le i}\big(\ind_{\{X_v=c\}}-\pi_c(g_v)\big).
\]
For a matching list the difference $E^f-E$ has BV norm $O(1)$, since each increment costs $O(P^{-1}+P^{-2})$ by right-endpoint integration and the curve error. Thus $A_{i,c}^{xy}(E^f_{ic}-E_{ic})/P$ goes into the BV remainder of Lemma~\ref{l:bv}. The pointwise curve error remains $O(P^{-2})$. The same pathwise argument gives
\begin{equation}\label{eq:betbound45}
 \log(p_f/G)\le C\{V_*+(1+D_*)U_*\}/P+Cb/P^2 .
\end{equation}
In fact $D_*\le C(1+U_*)$ on every path for this list. Solve the Poisson equation of Lemma~\ref{l:tail} at $g_i$. The vectors $w_i$ have bounded BV norm by smoothness on the positive matrix range. The coboundary telescopes up to bounded variation. The other summand equals $\sum_{x,y}g_{i,xy}w_i(y)Z_i^{xy}$, so summation by parts proves the claim.

\smallhead{Bets and forecasts.}
Put $B_g=1/\min_{i,x,y}g_{i,xy}$. For all coordinate choices use the increments
\[
 Y_i= Z_i^{xy}/B_g
 \quad\text{or}\quad
 Y_i= \frac{Z_i^{xy}}{B_g}\,
 \frac{\max(-d,\min(d,E_{ic}))}{d},
 \qquad d=1,\ldots,b .
\]
Each has magnitude at most one and conditional mean zero under $G$, since $E_{ic}$ is known before $X_{i+1}$. For each $j\in[b]$ and integer $k\in[-b,b]$, multiply the chain probabilities through time $j$ by
$1+kY_i/(2b)$, evaluating $Y_i$ at each possible next outcome. Thereafter use the original chain. These are positive normalized forecasts at every history. Use the equal mixture of all resulting block laws over lists, increments, $j$ and $k$, updating weights by likelihood after each outcome.

Fix the matching list and write $W\ge0$ for the largest log likelihood ratio to $G$ among its bets, including $k=0$. For any one increment and horizon put $s=\sum_{i\le j}Y_i$. Taking the nearest integer to $s$ and using $\log(1+x)\ge x-x^2$ for $|x|\le1/2$ gives
\[
 W\ge ks/(2b)-k^2/(4b)\ge (s^2-1/4)/(4b).
\]
Hence $U_*\le B_g\sqrt{4bW+1}$. Taking $d=\max(1,\lceil D_*\rceil)\le b$ retrospectively selects an unclipped bet, giving $V_*\le d B_g\sqrt{4bW+1}$. All choices were present before observing the outcomes. Since $B_g\le 2/\lambda$, \eqref{eq:betbound45} is at most $C(b/P)(1+W)$. Choose $\delta$ so this is at most $1+W$. Thus some bet dominates the reader's likelihood up to a factor $e$ on each path. There are only $O_m(b^3)$ bets per list. The mixture costs $O_m(\log^2(2P))$ regret per block.

\smallhead{Unknown constants and bit complexity.}
Mix the whole-word learners for $\delta=2^{-q}$, $1\le q\le\lceil\log_2(2n)\rceil$, and an all-uniform learner. Each scale predicts uniformly until $P\ge2/\delta$. If a required small scale is absent, $n=O(1/\delta)$ and uniform prediction suffices at that cost. Otherwise the cost through all blocks is $O_m(\delta^{-1}\log^3(2n))$, plus $O(\log\log(3n))$ for mixing scales. At fixed $m$ the discrete matrices and their stationary laws have $O_m(\log^2(2n))$-bit numerators and denominators by polynomial evaluation and fixed-size linear solves. Discrepancies and individual path likelihoods have polynomial bit length by summing and multiplying at most polynomially many such rationals. Even a common denominator formed by multiplying all individual denominators for a block has $n^{O_m(\log(2n))}$ bits. One can recompute each conditional as a ratio of mixture prefix probabilities, multiplying completed block probabilities only within each scale. This gives the claimed total bit bound by elementary integer arithmetic, with no real-valued network oracle.

\smallhead{Dependence on the bounds.}
We justify that $\delta^{-1}$ can be taken at most $\mathcal E$, where $\mathcal E$ below denotes a possibly changing $\exp(C_m(A^3+T A^5))$. The useful point is to normalize the old sources \emph{before} iterating a derivative bound. Scores have magnitude at most $A^3$, and one may take $\lambda=m^{-1}e^{-2A^2}$. The stationary and Poisson inverses have norm $O_m(1/\lambda)$ on this real range. Indeed mean-zero rows contract in $\ell_1$ by $1-m\lambda$ under the kernel, so the geometric inverse there has norm at most $1/(m\lambda)$. Splitting off the invariant row gives the full inverse bound, also for the uniform-row formula. The inverse perturbation identity then gives analytic neighborhoods of radius at least $e^{-C_m A^2}$ and derivative bounds $e^{C_m A^2}$.

Write $\Psi(z,W)$ for the residual increment before multiplication by $h$, using the pair $O(z)+W$ in \eqref{e:det}. For a complex query within $cA^{-5}$ of the real state box and $\nm W\le e^{-C A^3}$ with $C$ large,
\[
 \nm{\partial_z\Psi}\le C A^5,\qquad
 \nm{\partial_W\Psi}+\nm{\partial^2\Psi}\le e^{C' A^3}.
\]
Indeed each old exponential changes by a relative $O(A^2\nm{\Delta z})$. The denominator therefore dominates a fixed fraction of the sum of absolute old weights with the same normalization, itself at least $c e^{-A^3}$. Values are bounded by $A^2$, and differentiating the normalized ratio in $z$ at fixed $W$ costs at most $C A^4$. The row map adds a factor $A$. Taking $c$ small and $C$ large keeps the preactivation within a fixed pole-free strip with bounded $\tanh$ derivatives. The other derivatives follow by direct differentiation. Local source contributions $W$ and their first two query derivatives are at most $e^{O_m(A^3)}$ times $r$ in the analytic argument or $b/P$ on a real block, directly from $F$.

Consequently the deviation recursion of Lemma~\ref{l:analytic} has multiplier $1+C A^5 h_j$ and forcing $h_j r e^{O_m(A^3)}$ for sufficiently small $r$. The same holds for the density comparison with forcing multiplied by the density discrepancy. The new source derivatives in that multiplier are absorbed by making $r e^{O_m(A^3)}\le1$. Iteration costs at most $e^{C T A^5}$, so one can close the neighborhoods and contraction with $r^{-1}\le\mathcal E$. The derivative bounds from Cauchy's estimate are then at most $\mathcal E$.

For clarity, the BV induction also needs a controlled multiplier. The real query increment recursion at fixed symbol has the same multiplier and forcing $h_j e^{O_m(A^3)}/P$, giving increments at most $\mathcal E/P$. For the query change, the derivative of $z\mapsto\Psi(z,W_i(z))$ along the comparing segments has sup norm $O(A^5)$ and total variation at most $\delta\mathcal E$ by the second derivative bound and the $O(e^{C A^3}/P)$ increments of the local sum in $C^1$. In the source change only the changing local states multiply the preceding error constant $K_j$ of Lemma~\ref{l:bv}, and their sum has the additional factor $b/P$. The occupancy terms have bounds independent of $K_j$. Hence
\[
 K_{j+1}\le (1+h_j(C A^5+\delta\mathcal E))K_j+h_j\mathcal E .
\]
Here the bounds in $\mathcal E$ are fixed before shrinking $\delta$. Taking $\delta\mathcal E\le1$ and iterating gives $K_j\le\mathcal E$. All remaining bounds, including the curve approximation threshold, the variation of the Poisson solutions and the constants in \eqref{eq:betbound45}, use only fixed sums and products of these estimates. A dyadic $\delta$ with $\delta^{-1}\le\mathcal E$ thus meets all requirements.
\end{proof}

In particular, for fixed $T,m$, allowing $M_0=o((\log\log n)^{1/5})$ gives regret at most $(\log n)^{3+o(1)}$. This is a sufficient growth condition. The argument does not identify a sharp transition as scores or margins vary.

\subsection{Growing residual and readout norms}\label{sec:margin45}

\begin{corollary}\label{cor:margin45}
Fix $T$ and $m$. Bound the lookup entries, the absolute entry sum of $Q$ and the maximum absolute row sum of $D$ by one. Allow the row bounds on $B_{\rm loc},C,U$ and the bias bound to be $M\ge1$. The learner of Theorem~\ref{th:bet45} has regret at most
\[
 \min\{C_m n,\ \exp(C_{m,T}M)\log^3(2n)\}.
\]
This includes binary uniform attention with $D=I$.
\end{corollary}
\begin{proof}
Real states have norm at most $1+T$. Hence $F$ and its first two derivatives are bounded by $C_T$ on a fixed complex neighborhood, and the real old denominator is at least $e^{-(1+T)^2}$. One may take $\lambda=m^{-1}e^{-2M(1+T)}$. The stationary and Poisson inverse estimates in Theorem~\ref{th:bet45} therefore cost at most $E=\exp(C_{m,T}M)$, allowing the constant to increase below.

For $\Psi(z,W)$ in that proof, take the complex query distance to the real box and $\nm W$ at most $c_T/M$. The normalized value has bounded first two derivatives before multiplication by $C$. The preactivation then stays in a fixed pole-free strip, giving first and second derivative bounds $C_T M$ and $C_T M^2$ for $\Psi$. The analytic deviation recursion has multiplier $1+C_T M h_j$ and forcing $C_T M h_j r$. The density comparison adds the density discrepancy factor to the forcing. Iteration costs at most $e^{C_T M T}$. Keeping the state perturbation below $c_T/M$ also controls the complex softmax. Thus the contraction and tube conditions admit $r^{-1}\le E$.

The real query increments are at most $E/P$ by the same recursion with $1/P$ replacing $r$. As before, derivative variation costs at most $\delta E$, and changing the local sources costs a factor $b/P$. Consequently
\[
 K_{j+1}\le (1+h_j(C_T M+\delta E))K_j+h_j E .
\]
Choosing $\delta E\le1$ before iteration keeps $K_j\le E$. The remaining list, Poisson and betting estimates use fixed products of such bounds, so $\delta^{-1}\le E$ suffices after enlarging the constant. The uniform component gives the linear bound.
\end{proof}

\smallhead{A matching scale.}
Write $\mathcal U(M)$ for the binary class of Corollary~\ref{cor:margin45} with $Q=0$, $D=I$ and arbitrary finite depth.
\begin{theorem}[Growth of local gains]\label{t:pulse}
For sufficiently large $M,n$,
\[
 c_T\min(n,e^{c_T M})\ \le\ R_n(\mathcal U(M))\
 \le\ \min\{n\log 2,e^{C_T M}\log^3(2n)\}.
\]
Thus regret is bounded by a fixed power of $\log(2n)$ along a sequence of budgets if and only if $M=O_T(\log\log n)$. The onset of linear regret is on the scale $\log n$ up to constant factors.
\end{theorem}
\begin{proof}
The upper bound follows from the corollary and uniform prediction. For the converse fix the first bit and take independent fair bits thereafter. Let $q_i$ be the fraction of ones through row $i$. At each $i$ with $n/2<i\le n$ and $\gcd(i,i q_i)=1$, the fraction occurs at no other prediction row since its reduced denominator is $i$. Two distinct empirical frequencies differ by at least $1/n^2$.

The expected number of these rows is $\Omega(n)$. Indeed $iq_i$ is a translate of a binomial variable with $i-1$ trials. Its mass in any residue class modulo $p$ is at most $1/p+O(n^{-1/2})$ by unimodality and the maximum atom bound. The masses of any two residue classes differ by at most the total variation of the sequence of point masses, by summing differences over disjoint intervals. Each $i$ has at most four prime divisors above $n^{1/4}$, contributing $o(1)$ in total. A union bound for the smaller primes, summed over rows, gives at most
\[
 \sum_{p\le n^{1/4}\ {\rm prime}}
 (n/(2p)+1)(1/p+O(n^{-1/2}))
 \le \frac n2\sum_{j\ge2}j^{-2}+o(n).
\]
The sum of reciprocal squares starting at two is less than one.

\smallhead{A bounded-time threshold.}
Take $a=\min(1,T/5)$ and use a local scalar amplification for duration $d>0$, with $\lceil dM\rceil$ equal steps of $z\gets z+h\tanh(Mz)$. The sign is preserved. For $M$ sufficiently large at fixed $d$, each step while $|z|\le1/M$ increases the magnitude by a factor at least $1+Mh/2\ge5/4$. After that it grows at speed at least $\tanh(1)$. Consequently for $M\ge C_d\log(2n)$, an initial magnitude at least $c/n^2$ reaches at least $d/8$ by the end, for any fixed $c>0$ after adjusting $C_d$. Indeed the threshold is reached within the first half of the steps. The Lipschitz constant of the full amplification is at most $e^{Md}$.

\smallhead{A hindsight reader.}
Place a pair of thresholds at $q_i\pm1/(3n^2)$ for each identifiable row. In one uniform update of length $a$ write $a\tanh(q-\theta)$ at each threshold $\theta$ from the current empirical frequency $q$. At all observed frequencies the magnitudes are at least $a/(6n^2)$. Amplify the channels simultaneously for time $a$. With another update of length $a$ write $a\tanh(Mz)$ into fresh channels. Each result differs from the signed value $\pm a$ by at most $2a e^{-aM/4}$.

In a fresh scalar take the lower-threshold channel minus the upper-threshold channel in each pair, multiply by the sign of the corresponding next bit ($+1$ for one), sum and divide by $2n$. This is one row of absolute sum at most one. Apply $a\tanh$ to this row in a step of length $a$. At selected rows the preactivation is the correct sign times $a/n$ up to $2a e^{-aM/4}$, and elsewhere it is zero up to that error. Amplify this last scalar for duration $d=a/8$. When $M\ge C_T\log(2n)$, its final magnitude is at least $d/8$ with correct sign at selected rows. At every other row it is at most $2a^2 e^{-(a/4-d)M}=o(1)$. Use this scalar as binary log odds. The total time is $4a+d\le T$. All other coordinates are held by zero updates. The initial bit is available from a static coordinate. These are genuine causal readers chosen after the word, with width $O(n)$ and depth $O_T(M)$.

Every learner incurs expected loss at least $n\log 2$ under the fair law. The hindsight reader saves a fixed amount at each selected row and loses at most $o(1)$ per other row, proving linear regret in this regime. Finally minimax log-loss regret for a fixed class is nondecreasing in the horizon. In the likelihood sum, summing the pointwise supremum over extensions dominates the supremum of the prefix probabilities. Apply the linear result at $\min(n,\lfloor e^{c_T M}\rfloor)$ with small $c_T$. This proves the lower bound.
\end{proof}

This boundary concerns local and readout gains with bounded lookups. It is an obstruction even with uniform attention. It does not identify an exact critical inverse temperature when only the scores vary. For a common growing bound $M_0$ on all blocks, the same lower bound forces $M_0=O_T(\log\log n)$ if regret is polylogarithmic. The sufficient condition from Theorem~\ref{th:bet45} leaves a gap for that larger family.

\section{Tools for lower bounds}
Let a finite message $M$ select a word law $Q_M$ and an associated network law $p_M$. The initial symbol is fixed. For any predictor $\widehat P$ the expectation of the log ratio against the best reader is at least
\begin{equation}\label{e:mi}
 \E\log(p_M(X)/\widehat P(X))
 \ \ge\ I(M;X)-\E_M\operatorname{KL}(Q_M\Vert p_M).
\end{equation}
Indeed insert $Q_M$ and the mixture $\bar Q$ in the ratio. The remaining term $\operatorname{KL}(\bar Q\Vert \widehat P)$ is nonnegative. This elementary misspecification argument \cite{fp} lets us design independent observations whose conditional probabilities follow a deterministic trajectory. The trajectory may be very unlikely under the associated reader. The cost in \eqref{e:mi} is in the indicated direction.

\begin{lemma}[Tracking in expected log loss]\label{l:track}
Suppose the network logits are uniformly bounded Lipschitz functions of a fixed finite list of empirical marginal frequencies $q_i$ of token attributes. Let $v(s)$ be a bounded smooth path with bounded first derivative on the observed log-time interval $[0,\log n]$. At each step $i\ge1$ draw $X_{i+1}$ independently using these same logits evaluated at $v(\log i)$. Let $r(s)$ be the marginal attribute probabilities under those logits at $v(s)$. If
\[
 v'(s)=r(s)-v(s),
\]
then the resulting auxiliary law $Q$ has $\operatorname{KL}(Q\Vert p)=O(\log(2n))$ against the reader law $p$, uniformly with the indicated bounds.
\end{lemma}
\begin{proof}
We have $(t v(\log t))'=r(\log t)$. The sum of the marginal probabilities through time $i-1$ differs from the integral over $[1,i]$ by $O(\log(2i))$ since the derivative in physical time is $O(1/t)$, or by Lipschitz comparison on unit intervals. Including the fixed first symbol gives $\nm{\E q_i-v(\log i)}=O(\log(2i)/i)$. Independence gives variance $O(1/i)$ per frequency. Conditional categorical divergence is at most a constant times squared logit discrepancy by the Hessian bound for log-sum-exp. Take expectations and sum the chain rule, using $\sum_i\log^2(2i)/i^2<\infty$.
\end{proof}

\subsection{Independent values from a bounded readout}
In fixed dimension $d$ on a fixed box in $\R^d$ let
\[
 \Phi_\theta(u)=\tanh(\theta^\T(1,u)),\qquad \nm\theta_1\le1.
\]
Consider finite linear combinations with absolute coefficient sum at most one. We also use the centered family $\Phi_\theta(u)-\Phi_\theta(u_0)$ for a fixed anchor.

\begin{lemma}\label{l:grid}
Suppose $N\le Ck^2$ points $u_j$ in the box admit cardinal polynomials of degree at most $Ck$ and absolute power coefficient sum at most $e^{Ck}$. Each cardinal is one at its own point and zero at the others. Then the evaluation vectors of the above combinations contain the cube $[-e^{-C'k},e^{-C'k}]^N$. For the centered family the same holds if the cardinals vanish at $u_0$. The functions have uniformly bounded sup norm and first derivatives. At most $N+1$ terms suffice.
\end{lemma}
\begin{proof}
For any $\nm c_1=1$ a cardinal at a point of maximum $|c_j|$ gives a weighted value of magnitude at least $1/N$. In the centered case add a signed mass $-\sum c_j$ at the anchor. Its presence does not change this test. Thus one monomial has a signed sum of magnitude at least $e^{-C_1k}$. Homogenize to odd degree $D\le C_2k$ using the first coordinate of $(1,u)$. This gives a coordinate entry of a symmetric moment tensor. Polarization gives a diagonal evaluation at $\nm\theta_1\le1$ with magnitude at least $e^{-D}$ times the entry. Indeed evaluate its diagonal polynomial at $D^{-1}\sum_j\sigma_j e_{i_j}$ and average against $\prod_j\sigma_j$ for independent uniform signs. The result is $D!D^{-D}$ times that entry.

The signed sum of $\Phi_{t\theta}$ as a function of $t$ is analytic and bounded on a fixed complex disk about zero. Its coefficient at degree $D$ has magnitude at least $e^{-C_3 k}$. Writing $\tanh z=\sum_{j\ge0}(-1)^j a_j z^{2j+1}$ gives $a_0=1$ and $(2j+1)a_j=\sum_{i<j}a_i a_{j-1-i}$ from the differential equation. Induction gives $a_j\ge3^{-j}$.

The supremum on a sufficiently small fixed real interval inside $[-1,1]$ is therefore at least $e^{-C_4 k}$. Rescale this interval to $[-1,1]$ so the analytic radius exceeds $8e$. The coefficient changes by at most an exponential factor in $k$. Interpolating a polynomial of degree $N'$ on equally spaced points of this interval costs at most $(2e)^{N'}$ in the sum of the absolute coefficient norms of its cardinal polynomials. The denominators have absolute values $(2/N')^{N'}j!(N'-j)!$ and the numerator coefficient sums are at most $2^{N'}$. Apply this to the Taylor truncation of degree $N'=C_5 k$, whose uniform error is $O((8e)^{-N'})$. Taking $C_5$ large proves the real supremum bound.

The symmetric convex hull of the single-neuron evaluation vectors is compact and has support at least $e^{-C_4k}$ in every unit $\ell_1$ direction. Separation gives the cube inclusion. Carath\'eodory's theorem gives the term count. The derivative assertion follows from the norm bounds.
\end{proof}

We will repeatedly use that $s\asymp k$ real nodes in a bounded interval with pairwise separation at least $c/k$ have cardinal polynomials of coefficient sum $e^{O(k)}$. In increasing order, the denominator for node $j$ has magnitude at least $(c/k)^{s-1}(j-1)!(s-j)!$. The numerator costs at most $C^s$. The factorials remove the apparent $k\log k$ loss.

\smallhead{Realizing the logits.}
Any fixed finite collection of sums of bounded affine $\tanh$ features of empirical marginals can be implemented in one uniform layer, with parameter budget depending on the maximum absolute input row sum, absolute bias and total coefficient sum per logit. Initialize static attribute indicators and a constant one by lookup. Use $D=I,Q=0,B_{\rm loc}=0$, leaving these channels unchanged, and allocate zero-initialized channels to the features, with the affine map on averages in $C,b$. With step $h=\min(1,T)$ divide each feature's output coefficient by $h$. A constant correction uses the unchanged one. The number of features may grow while the budget stays bounded.

\subsection{Reading a message}
If $N$ independent uniform indices each have $B_*$ possible values and can individually be decoded with error at most $1/10$, then $I(M;X)\ge cN\log B_*$. For each index, reveal the correctness flag and on error its alternative index. The resulting conditional entropy bound is the binary entropy of $1/10$ plus $(1/10)\log(B_*-1)$. Sum by subadditivity. A window of $L$ independent bounded observations has sample-mean error greater than $h$ with probability at most $2\exp(-cL h^2)$ for common fixed bounds, even with changing means.

\section{A cubic logarithm from periodic frequency paths}\label{sec:cycle}
We begin with an exact product construction on 18 symbols. A split symbol reduces this number to ten. A different design in Section~\ref{sec:four} requires just four. The time variable in this section is $s=\log i$.

\subsection{Two periods with a controlled ratio}
On the three-symbol simplex use the first two coordinates and let $o=(1/3,1/3)$. We need logit maps $A$ for which
\begin{equation}\label{e:ode}
 v'=\operatorname{softmax}(A(v))-v
\end{equation}
has a periodic solution. Here and below we either keep all three coordinates or project the equation to the first two. Stable periodic orbits of logit dynamics are known \cite{ho}. The details below ensure a continuously tunable period and a bounded neural implementation.

\begin{lemma}\label{l:annulus}
For all sufficiently large integers $k$ there are two triples of bounded affine $\tanh$ sums $A,B$ and periodic solutions $v_A,v_B$ of \eqref{e:ode} for the two maps, with periods $T_A,T_B$ such that
\[
 T_A/T_B=1+1/k.
\]
The numbers of terms, all individual parameters and coefficient sums are uniformly bounded. Periods are bounded above and away from zero. Each solution has an arc of a fixed positive fraction of a turn on which its first coordinate has derivative of constant sign and magnitude bounded below, in time measured in turns.
\end{lemma}
\begin{proof}
Write $z=v-o$, $r=|z|$ and let $J$ denote positive quarter rotation. On a narrow annulus around a small fixed $\rho>0$ prescribe the planar velocity
\[
 W(z,\omega)=(\rho^2-r^2)z+\omega Jz,\qquad 1\le\omega\le2.
\]
The desired first two probabilities are $v+W$, with the third their complement. For sufficiently small $\rho$ they are positive on a rectangular neighborhood of the annulus for all $\omega$. Their logarithms are smooth there. Approximate the three log functions jointly in position and speed in $C^1$ by finite sums of affine $\tanh$ units to arbitrarily small fixed error. For completeness, on a small enough rectangle the probabilities relative to $1/3$ differ from one by less than $1/2$, so truncating the log series yields polynomial approximations including first derivatives. Homogenize each monomial with a constant coordinate to odd degree $D$ and express it by polarization as a sum of $D$th powers of affine functions. The $D$th derivative of $\tanh(tL)$ at $t=0$ is a nonzero multiple of $L^D$. Finite differences approximate this derivative in $C^1$ on the compact box. Everything so chosen is fixed before $k$ is chosen. Fixing $\omega$ simply varies biases over a bounded range.

The resulting velocity is arbitrarily $C^1$ close to $W$. In angle time $\phi$ the target radial equation is $\ud r/\ud\phi=r(\rho^2-r^2)/\omega$. On a sufficiently narrow annulus its radial derivative is bounded above by a strictly negative constant. The vector field points inward at both radial boundaries and the angular speed is positive. These properties persist under the approximation. The radial return map after $2\pi$ is a uniform contraction of the radius interval by the scalar variational equation. Its fixed point varies continuously in $\omega$, as does the period by integration of inverse angular speed. The period is uniformly close to $2\pi/\omega$. Fix the first speed at $3/2$. For a sufficiently accurate approximation the ratio of its period to that at speeds one and two lies strictly on opposite sides of one, with fixed slack. The intermediate value theorem produces the second speed. On an angle interval about $\pi/2$ the angular term in the first velocity component dominates the radial term uniformly, yielding the required monotone arc.
\end{proof}

\subsection{How a path visits a two-dimensional design}
Take $k=\lfloor c_0\log n\rfloor$ for a small constant $c_0>0$. In $[0.92\log n,0.98\log n]$ there are at least $k$ consecutive complete periods of $v_A$ for large $n$. Choose $k$ phases equally spaced on a closed subarc of its monotone arc. Their first coordinates $u_j$ are separated by $c/k$. Each phase is revisited in every selected period. From one such visit to the next, the phase of $v_B$ advances $1/k$ turn modulo one. Thus for each $j$ at least $ck$ visits fall in a fixed monotone subarc of $v_B$, giving second values $w_{jl}$ separated in that row by $c'/k$.

There are $N\asymp k^2$ points $(u_j,w_{jl})$. They need not form a rectangular grid. The product of the univariate cardinal at $u_j$ and the cardinal at $w_{jl}$ \emph{within its row} vanishes at every other point. Both factors have degree $O(k)$ and coefficient norm $e^{O(k)}$. By Lemma~\ref{l:grid} we can prescribe independently at each point one of $B_*=\lceil e^k\rceil$ equally spaced values in $[-e^{-Ck},e^{-Ck}]$ for a function $F$ with uniformly bounded coefficients and derivatives. Use uniform independent choices. The visits and their times do not depend on this message.

\subsection{Realizing a message with genuine shifts}
Use symbols $(a,b,d)\in[3]\times[3]\times\{0,1\}$, with $q_A,q_B$ the two three-symbol empirical marginals. Use logits
\[
 A_a(q_A)+B_b(q_B)+d\,F(q_{A,1},q_{B,1}).
\]
The softmax factorizes. The first two coordinates have the prescribed conditional marginal laws and the third has success probability $\sigma(F)$ for $\sigma(v)=(1+e^{-v})^{-1}$. The auxiliary product law draws each symbol after the initial one with these logits at $(v_A(\log i),v_B(\log i))$. Lemma~\ref{l:track} applies to those two marginals at a cost of $O(\log n)$, regardless of the message.

For a visit at log time $s$ start a window of $\lfloor n^{0.58}\rfloor$ predictions at $\lceil e^s\rceil$. These indices are within the word for large $n$. The log-time drift throughout the window is $O(n^{-0.34})$, including rounding. The sample mean of the third bit thus estimates the logistic transform at the point within $O(n^{-0.28})$ except with probability $2\exp(-c n^{0.02})$, by bounded derivatives and concentration. The spacing of the transformed levels is at least $c e^{-(C+1)k}$ since the derivative of $\sigma$ is bounded below on the range. Take $c_0$ sufficiently small so the error is smaller than half this spacing. Each message coordinate can be read reliably. We do not need independent decoding events. Equation~\eqref{e:mi} gives
\[
 R_n(\mathcal F_1)\ge c N\log B_*-C\log n=\Omega(\log^3 n).
\]
The width used is $O(\log^2 n)$ by Lemma~\ref{l:grid}.

\subsection{Ten symbols suffice}
Use the nine pair symbols $(a,b)$, splitting just $(1,1)$ into two copies. Give the other eight logits $A_a+B_b$ and the copies logits
\[
 A_1+B_1-\log 2\ \pm\ \eta F,\qquad \eta=n^{-0.26},
\]
where the marginals count both copies as the same pair. For the auxiliary distribution draw the two independent coordinates at the deterministic trajectories as before. When the special pair occurs choose its copy with log odds $2\eta F$ evaluated on the same trajectories. This keeps both marginals exact.

At a common state, merging the two model copies adds $\log\cosh(\eta F)=O(\eta^2)$ to the special pair logit. The true model on ten symbols equals the ideal split model at that state with both special logits increased by this common amount. Indeed the ideal conditional split uses log probabilities $\pm\eta F-\log(2\cosh(\eta F))$. Consequently the expected squared logit error from the auxiliary law to the actual model is $O(1/i+\log^2(2i)/i^2+\eta^4)$ by the same marginal calculation as Lemma~\ref{l:track}. The new divergence charge is only $O(n\eta^4)=o(1)$ in addition to the logarithmic cost.

In each window average a variable equal to $+1,-1$ on the corresponding copies and zero elsewhere. Its mean at a visit is the known positive special pair probability times $\tanh(\eta F)$, so the spacing is at least $c n^{-0.26} e^{-(C+1)k}$. The same window error is sufficient upon taking $(C+1)c_0<0.02$. This gives the cubic lower bound also for ten symbols. For any larger fixed alphabet duplicate a symbol into $r$ identical copies as needed, subtract $\log r$ from its logit for each copy, and split uniformly in the auxiliary law. Merging the copies preserves the statistics and both likelihood comparisons. The next construction removes the need for a dedicated pair of copies.

\subsection{Four symbols suffice}\label{sec:four}
We now remove both the product alphabet and the dedicated signal symbol. We construct a single baseline on the three-dimensional simplex of four probabilities. Its frequency path has a two-dimensional set of visits. A small change to one logit transmits the message even though it changes that path. We decode by subtracting the baseline at the observed frequencies.

\begin{lemma}[A recurrent design]\label{l:torus}
There is a fixed four-logit map $A$ of finite affine $\tanh$ sums and a forward solution $v$ of \eqref{e:ode} in the interior of the four-symbol simplex with these properties. In the first three simplex coordinates the velocity has derivative norm at most $.01$ on a neighborhood of the orbit. In any sufficiently long log-time interval of length $H$ and for any large integer $k\le cH$, one can choose $k$ separated values of $v_1$, with gaps at least $c'/k$. At each such value the orbit visits at least $c'k$ values of $v_2$ with pairwise gaps at least $c'/k$.
\end{lemma}
\begin{proof}
Work about $o=(1/4,1/4,1/4)$ in the first three coordinates. For angles $\theta,\varphi$ in turns and $|u|\le b$, embed a closed tube by
\[
 o+\big((R+(r+u)\cos(2\pi\varphi))\sin(2\pi\theta),\
 (r+u)\sin(2\pi\varphi),\
 (R+(r+u)\cos(2\pi\varphi))\cos(2\pi\theta)\big)
\]
with $0<b<r/4$, $R>3r$ and $R$ small enough for strict interiority. On a slightly larger tube take the field
\[
 \theta'=\lambda,\qquad \varphi'=\lambda\omega,\qquad
 u'=-\lambda u,\qquad .55\le\omega\le .70.
\]
Take fixed $\lambda>0$ small. In Cartesian coordinates this velocity $V$ has derivative norm below $.005$ and $v+V$ with the complementary fourth coordinate is strictly positive. Approximate the log probabilities jointly in Cartesian coordinates and $\omega$ in $C^4$ by fixed finite affine $\tanh$ sums. For this approximation take a smooth cutoff inside the larger tube, extend the log functions to a box, and approximate by tensor Bernstein polynomials on the rescaled box. Derivatives through order four converge uniformly since the differentiated polynomials average scaled finite differences, which converge to the corresponding derivatives, and the binomial nodes concentrate uniformly. The finite-difference ridge argument of Lemma~\ref{l:annulus} works through four derivatives. Fix the approximation sufficiently accurate below. The resulting field has the required derivative bound, points inward on the two boundary tori and has positive $\theta'$.

\smallhead{A return map.}
On the section $\theta=0$ the one-turn map $(f,g)$ on $(\varphi,u)$ is uniformly $C^4$ close to $(\varphi+\omega,e^{-1}u)$, by differentiating the flow in angle time on a compact interval. Its invariant graph $u=a(\varphi)$ is $C^3$, arbitrarily small in that norm and continuous in $\omega$ in the uniform norm. Starting from zero, define the next graph $\tilde a$ by
\[
 \tilde a(f(x,a(x)))=g(x,a(x)).
\]
For graphs of small $C^4$ norm the first argument on the left is an increasing degree-one diffeomorphism. For $1\le j\le4$, differentiating $j$ times gives
\[
 \|\tilde a^{(j)}\|_\infty
 \le (e^{-1}+O(\epsilon_0))\|a^{(j)}\|_\infty+O_j(\epsilon_0)
\]
where $\epsilon_0$ bounds the $C^4$ map perturbation. Indeed the leading divisor is $(f_x+f_u a')^j=1+O(\epsilon_0)$, the coefficient from $g_u$ is $e^{-1}+O(\epsilon_0)$, and other terms contain a derivative of the perturbation. The order-zero bound follows directly. Thus a small closed $C^4$ ball maps inside itself. In comparing two outputs the inverse base points move at most $O(\epsilon_0)$ times the sup distance between input graphs. This gives sup contraction with factor $e^{-1}+O(\epsilon_0)$. Uniform convergence, compactness in $C^3$ and continuity of the iterates in the parameter prove the assertions.

The return diffeomorphism on this graph has a lift within $O(\epsilon_0)$ of translation by $\omega$. Its rotation number is continuous and within that error of $\omega$. Indeed the largest and smallest displacement of its $l$th iterate differ by at most one by monotonicity and periodicity. Dividing by $l$ gives continuous upper and lower bounds with the same limit by subadditivity and superadditivity. Fix $\omega$ giving rotation number $\alpha=(\sqrt5-1)/2$. This number satisfies $|\alpha-a/d|\ge c/d^2$ by its quadratic equation. By Khanin and Teplinsky \cite[Theorem~1]{kt}, the $C^3$ diffeomorphism is $C^1$ conjugate to this rotation (take smoothness $2+1$ and Diophantine parameter $1/2$). In particular any $k$ consecutive crossings have circle separation at least $c/k$ in $\varphi$, using the bounded derivative of the conjugacy to rotation. A fixed open arc receives at least $c_{\rm arc}k$ of those crossings, uniformly in the starting point, by uniform distribution of irrational rotations. For example approximate a continuous bump under the arc indicator by trigonometric polynomials and sum geometric series.

\smallhead{Two observable coordinates.}
Near $\theta=\varphi=0$ on the graph, the first Cartesian coordinate crosses $1/4$ with positive speed, and the second increases along the section with derivative bounded below. These properties persist at the nearby sections $v_1=1/4+t$ for all $0\le t\le t_*$, by smooth dependence and transversality. In detail, the second coordinate at the crossing is a function of the original section parameter $\varphi$, with uniformly positive derivative on a common small arc. Choose $k$ equally spaced $t$'s there. In each interval of length $H$ we can fit $k$ whole turns for $k\le cH$. The crossings starting in that arc supply separated second coordinates at each selected first coordinate. Start $v$ on the invariant graph. This proves the lemma.
\end{proof}

\smallhead{Sending and recovering the perturbation.}
Apply the lemma on $[.92\log n,.98\log n]$ with $k=\lfloor c_0\log n\rfloor$, reducing $c_0$ as necessary. Retain $\lfloor c'k\rfloor$ visits per row. Precisely the same row-wise cardinal construction and Lemma~\ref{l:grid} give $N\asymp k^2$ independent choices from $B_*=\lceil e^k\rceil$ levels of a function $F(v_1,v_2)$. Add $\eta F$ to just the first of the four logits, with $\eta=n^{-.26}$. Use the solution $v_F$ of the perturbed equation from $v(0)$ to define the independent auxiliary draws. The perturbation of the velocity is uniformly $O(\eta)$. Until departure from a fixed small neighborhood of the baseline path, Gronwall's inequality gives
\[
 \max_{0\le s\le\log n}\|v_F(s)-v(s)\|
 \le C\eta n^{.01}=O(n^{-.25}).
\]
Here the estimate is first applied up to the exit time. The right side rules out exit for large $n$ since the baseline stays in a compact subregion of the tube. The derivative test is on the segment between corresponding points. Lemma~\ref{l:track} gives divergence $O(\log n)$ with constants uniform over messages.

At a predetermined visit $s$, take $i=\lceil e^s\rceil$. Estimate probabilities $\hat p_1,\hat p_4$ in the same $n^{.58}$-length window as before, clipping below half a common positive lower bound. Let $q_i$ be the first three empirical coordinates through $i$. Decode from
\[
 \eta^{-1}\{\log(\hat p_1/\hat p_4)-A_1(q_i)+A_4(q_i)\}.
\]
The log odds estimate is accurate to $O(n^{-.28})$ with probability tending to one by the same concentration and time-drift bounds. By Lemma~\ref{l:track} and concentration, $\|q_i-v_F(s)\|\le n^{-.4}$ with probability tending to one. Thus the decoded value differs from $F(v_1(s),v_2(s))$ by $O(n^{-.02}+n^{-.25})$, using the uniform Lipschitz bound. For $(C+1)c_0<.02$ this resolves adjacent levels. As before the information is $\Omega(k^3)$ and the divergence costs only $O(\log n)$. Uniform duplication of symbols as above extends this proof to each $m\ge4$. The width bound is $O(\log^2 n)$ with an unspecified fixed overhead for the baseline. This argument establishes no practical scale at which the cubic rate is visible.

\section{How depth changes the binary rate}\label{sec:binary}
\subsection{A single update}

\smallhead{Upper bound.}
With one layer, write $q_i$ for the fraction of ones through the current row. For each possible current input, the averaged value is a ratio of affine functions of $q_i$ with real denominator bounded below, since all first-layer keys at equal symbols coincide. As in Lemma~\ref{l:analytic}, the logits are bounded analytic on a fixed complex neighborhood of $[0,1]$, independent of width. On each of a fixed number of short intervals a Taylor series of degree $C\log n$ in a scaled variable of magnitude at most $1/2$ suffices for $n^{-2}$ accuracy. Round the bounded coefficients to mesh $n^{-2}$. The log number of resulting experts is $O(\log^2 n)$, and their cumulative log-loss error is $O(1)$, since log loss is $2$-Lipschitz in logits in sup norm. The uniform mixture gives the upper bound by comparison with the closest expert.

\smallhead{Lower bound.}
Use the positive-class logit
\[
 f(q)=8\tanh(q-1/2)+\xi F(q),\qquad p(q)=\sigma(f(q))
\]
and the other logit zero. Take $F$ in the centered family in Lemma~\ref{l:grid} with anchor $1/2$, and fix $\xi>0$ sufficiently small. Then $p(1/2)=1/2$. At $\xi=0$ the derivative of $p$ there is two. Hence on a fixed interval $[1/2,1/2+\rho]$, uniformly in $F$,
\[
 c(q-1/2)\le p(q)-q\le C(q-1/2).
\]
Take the solution $v$ of $v'=p(v)-v$ with endpoint $v(\log n)=1/2+\rho$, integrating backward. It stays inside the interval for all earlier times and tends to $1/2$ at negative infinity by the two inequalities. This is the macroscopic urn path equation \cite{fr}. Lemma~\ref{l:track} applies on the observed time interval with constants independent of the reader.

Use $k=\lfloor c_0\log n\rfloor$ equally spaced points $q_j$ between $1/2+\rho/4$ and $1/2+\rho/2$. Include the anchor in the interpolation set so their cardinals vanish there. As above we can prescribe $\lceil e^k\rceil$ independent levels per point in a cube of radius $e^{-Ck}$. The values $p(q_j)$ are separated between levels by at least $c e^{-(C+1)k}$. The trajectories now depend on the message. The crossing of each $q_j$ occurs in physical time between $c_1 n$ and $c_2 n$, with fixed $0<c_1<c_2<1$, by integrating $1/(p(v)-v)$ from the point to the endpoint.

To decode, use the first empirical crossing after $\lfloor c_1 n/2\rfloor$. Under the auxiliary law, with probability tending uniformly to one the empirical fractions from that index onward differ from $v(\log i)$ by $O(n^{-1/3})$, by the mean estimate of Lemma~\ref{l:track}, Hoeffding and a union bound. At the starting index the trajectory is strictly below the lowest target with uniform slack by the same drift bound. At any time at least $(1+c_2)n/2$ it is above all targets with uniform slack. On this event a crossing exists, leaves room for a window of $\lfloor n^{1/2}\rfloor$ further predictions and occurs at a trajectory value within $O(n^{-1/3})$ of $q_j$, using the $O(1/n)$ empirical step. Throughout the window the trajectory changes by $O(n^{-1/2})$. The response fraction estimates $p(q_j)$ within $O(n^{-1/5})$ with probability tending to one. Here one may union bound Hoeffding's estimate over \emph{all} possible windows, so the choice of crossing introduces no independence assumption. As before take $c_0$ sufficiently small. The information is at least $c k^2$ at divergence cost $O(\log n)$ by \eqref{e:mi}. This proves the one-layer binary assertion.

\subsection{A binary depth separation}\label{sec:jet}

The binary problem with additional layers has the full cubic rate. The extra coordinates now come from nested averages of the same binary frequency. Simply obtaining a pair of imaginary eigenvalues in a two-state linearization would establish neither a stable periodic orbit nor a two-dimensional design. A single repeated cycle revisits the same curve. We instead use two successive averages and the return-map proof of Lemma~\ref{l:torus}.

\begin{theorem}[Binary words at three layers]\label{t:jet}
For fixed $T>0$ and sufficiently large fixed $M_0$, the class $\mathcal F_3$ of at most three updates on binary words has $R_n(\mathcal F_3)=\Theta((\log n)^3)$. Uniform attention and width $O(\log^2 n)$ suffice for the lower bound.
\end{theorem}
\begin{proof}
Let $q_i$ denote the fraction of ones. For a small fixed $c>0$ put $\phi(x)=\tanh(cx)/c$ and
\[
 r_i=i^{-1}\sum_{j\le i}\phi(q_j),\qquad
 v_i=i^{-1}\sum_{j\le i}\phi(r_j).
\]
A three-layer uniform network can use any bounded sum of affine $\tanh$ ridges in $(q_i,r_i,v_i)$ for its final binary log odds, subject to fixed bounds on inner affine rows and total readout mass. In layer one write $h\tanh(cq_i)$, with fixed $h=\min(1,T/3)$. In layer two preserve that coordinate and write $h\tanh(cr_i)$ from its average. In layer three all three arguments are available from the averaged static bit and the two averaged channels, rescaling the latter by $1/(hc)$. Each layer writes into fresh zero coordinates. All scale factors here are fixed before $n$.

In log time the equations for a success probability $p$ are
\begin{equation}\label{e:triple}
 q'=p(q,r,v)-q,\qquad r'=\phi(q)-r,\qquad v'=\phi(r)-v .
\end{equation}
First take the identity for $\phi$. We construct a field with a return map on a tube as before. For a small constant $\lambda>0$ use scaled coordinates $(z_0,z_1,z_2)$ representing $(z,z'/\lambda,z''/\lambda^2)$. In turns take
\[
 \theta'=\lambda,\quad \varphi'=\lambda\omega,\quad u'=-\lambda\kappa u,
\]
\[
 z=\tfrac12+(R+(a+u)\sin(2\pi\varphi))\cos(2\pi\theta)
                    +(a+u)\cos(2\pi\varphi)
\]
with $0<b<a/4$, $|u|\le b$, $3a<R$ and $R$ sufficiently small. Write $\mathcal D=\partial_\theta+\omega\partial_\varphi-\kappa u\partial_u$. The map into scaled coordinates is $(z,\mathcal Dz,\mathcal D^2z)$.

\smallhead{Embedding and observables.}
At $\omega=\kappa=0$ the pair $(-z_2/(2\pi)^2,-z_1/(2\pi))$ gives the angle $\theta$ and radius $R+(a+u)\sin(2\pi\varphi)$. Also $z_0+z_2/(2\pi)^2-1/2=(a+u)\cos(2\pi\varphi)$. Hence the map is a smooth embedding with smooth inverse on its image, including a slightly enlarged tube. This persists for sufficiently small positive $\kappa$ and a small closed positive interval of $\omega$ by compactness, local invertibility and separation of pairs away from the diagonal. Choose the interval to bracket a fixed quadratic irrational. At the section $\theta=1/4$ and near $\varphi=0$, $z_0$ crosses $1/2+a$ transversely at $u=\varphi=0$, and $z_1$ has nonzero derivative in $\varphi$ along the section. These properties persist for the nearby invariant graphs below. Thus $(z_0,z_1)$ supply the two coordinates for the visit construction.

\smallhead{Making the field a reader.}
In the scaled variables the field is $\lambda(z_1,z_2,G)$ with $G=\mathcal D^3z$ expressed via the smooth inverse. On the enlarged tubes the first derivative norm of this field is less than $.005$ for small fixed $\lambda$. Change coordinates by
\[
 v=z_0,\qquad r=z_0+\lambda z_1,\qquad
 q=z_0+2\lambda z_1+\lambda^2z_2 .
\]
The last two equations of \eqref{e:triple} now hold with the identity for $\phi$, and the first holds with
\[
 p=q+\lambda z_1+2\lambda^2z_2+\lambda^3 G.
\]
Both $q$ and $p$ stay in a compact subinterval of $(0,1)$. After fixing $\lambda$, take $c$ sufficiently small and approximate the desired log odds by a fixed finite sum of affine $\tanh$ ridges jointly in $(q,r,v,\omega)$ as before. The inverse on the family of tubes is smooth in the parameter, since the augmented embedding keeps $\omega$. The compact cutoff argument therefore applies. The $C^4$ error in scaled coordinates can be made arbitrarily small, since the linear change is now fixed and $\phi$ tends to the identity in $C^4$ on compact sets.

Use the graph construction of Lemma~\ref{l:torus} on the section $\theta=1/4$, replacing $e^{-1}$ by $e^{-\kappa}<1$. The perturbation is chosen small compared to this fixed contraction gap. Tune $\omega$ to attain the chosen irrational rotation number, using continuity in tube coordinates. Keep the field derivative below $.01$ in the scaled variables. Transversality and the nonzero section derivative just proved give the same separated array of visits in $(z_0,z_1)$. At the base point the crossing time has zero derivative in the starting phase since $\partial_\varphi z_0=0$ while $\partial_\theta z_0\ne0$. One can use a fixed small interval of levels just below $1/2+a$ immediately after the section near $\varphi=0$, restricting to a smaller arc so every selected level is crossed. The two observables are fixed linear functions $v,(r-v)/\lambda$ of the inputs to the final layer.

\smallhead{Auxiliary words and their cost.}
Use the same choice of $k$, row-wise interpolation on the resulting visits and logit perturbation $\eta F(z_0,z_1)$ as in Section~\ref{sec:four}. The scaled field changes by $O(\eta)$ with a fixed constant that can depend on $\lambda$. The perturbed solution from the same initial point stays within $O(n^{-.25})$ in the scaled coordinates through $\log n$ by the same exit-time argument. The analytic approximation of the baseline is fixed once. The perturbation changes the last logit only, so no approximation of the message to fixed absolute tolerance enters this estimate. Generate independent bits at the perturbed path probabilities, with the first input fixed.

Write $(\bar q,\bar r,\bar v)$ for the perturbed path and $s_i=\log i$. Under this auxiliary law
\[
 \|q_i-\bar q(s_i)\|_{L^2}+
 \|r_i-\bar r(s_i)\|_{L^2}+
 \|v_i-\bar v(s_i)\|_{L^2}=O(i^{-1/2}).
\]
The first estimate is Lemma~\ref{l:track}'s mean and variance calculation. For the second, the identity $(t\bar r(\log t))'=\phi(\bar q(\log t))$ controls the deterministic summation error by $O(\log(2i)/i)$. Minkowski's inequality and the Lipschitz bound give random error at most $C i^{-1}\sum_{j\le i}j^{-1/2}$. Repeat for the third estimate. This uses no independence of the nested averages. The expected log-loss divergence is therefore $O(\log n)$ by the chain rule.

At each predetermined visit, the three empirical inputs estimate the perturbed trajectory to $O(n^{-.4})$ with probability tending to one by Chebyshev's inequality since $i\ge n^{.92}$. Estimate the binary log odds from the independent auxiliary outputs in the $n^{.58}$ window, clipping probabilities away from both endpoints. Subtract the baseline log odds at those empirical inputs and divide by $\eta$. As before this recovers each chosen level with vanishing error. Hence \eqref{e:mi} gives $\Omega(k^3)-O(\log n)$, as required. Duplicating the binary symbols gives the same rate for three layers on every larger fixed alphabet.
\end{proof}

The construction uses different layers, fixed large coefficients and very long words. It leaves open whether two uniform layers suffice on binary words. The one-layer and three-layer binary conclusions give a strict separation without answering that intermediate question.

\section{What changes with an external signal}\label{sec:signal}
Here is a self-contained binary version of the design argument of~\cite{prev}. It also separates two kinds of position information.

\begin{proposition}\label{p:signal}
For fixed $m\ge2$, $T>0$, $M_0\ge1$, there is a single deterministic binary sequence $(a_i)_{i\ge1}$, known even to the learner, giving regret at least
$\exp(c(\log n)^{1/3})$ for all large $n$ in either experiment below.
\begin{itemize}
\item Use $a_i$ as input at row $i$ and predict a separate label $y_i\in[m]$. The learner may use past labels.
\item Predict the next symbol as before, appending $a_i$ to the initial lookup at each position $i$.
\end{itemize}
Two identical uniform updates suffice, with width allowed to grow.
\end{proposition}
\begin{proof}
We use Lemma~\ref{l:grid} on the unit sup cube, even in growing dimension and with up to $e^{Ck}$ points. Indeed $1/N\ge e^{-Ck}$ still holds there, polarization uses unit $\ell_1$ directions, and $|\theta^\T(1,u)|\le1$ keeps the scalar analytic radius uniform. Every allowed combination is $1$-Lipschitz in sup norm.

Construct the sequence in epochs $N<i\le2N$ for successive dyadic $N$, starting from a finite balanced prefix and returning to half ones at each endpoint. Write $q_i=i^{-1}\sum_{l\le i}a_l$. Set
\[
 s=\lfloor c_0(\log N)^{1/3}\rfloor,\quad J=2^s,\quad
 \Delta=1/(2J),\quad R=s+3,\quad d=\Delta/(4R),\quad \omega=\Delta/128 .
\]
In time $t=i/(2N)$ divide $[1/2,1]$ into $J$ blocks of length $\Delta$. In each, a baseline path $q(t)$ starts at $u_0=1/2$, visits $u_a=1/2+\omega a/R$ for $a=1,\dots,R$ in order and returns to $u_0$, taking total travel time $\Delta/4$ at speed $1/16$. It waits $d$ at each positive-index node and spends the remaining $\Delta/2$ at $u_0$ at the end.

The Lagrange polynomials of these nodes cost at most $(2R/\omega)^R=e^{O(s^2)}$ in absolute coefficient sum. With $k=s^2$ the lemma supplies combinations $f_a$, $1\le a\le R$, with $f_a(u_b)=\lambda_*\ind_{\{a=b\}}$ for $0\le b\le R$, where $\lambda_*=e^{-C s^2}$. Form the two-row matrix with columns
\[
 \left(\sum_{i\le N}f_a(q_i),\ \int_{\text{one baseline block}}f_a(q(t))\,\ud t\right)^\T .
\]
Choose a maximum absolute minor of order the rank. From each nonpivot function subtract the combination of pivot functions cancelling both rows. Each multiplier has magnitude at most one by Cramer's rule, with nothing to subtract at rank zero. Divide by three and retain $s+1$ such functions as $G=(G_0,\ldots,G_s)$. They still obey the unit budget. On their corresponding free nodes their values form $(\lambda_*/3)I$, and $G(u_0)=0$.

Enumerate $\zeta_j=(1,v_j)$ for $v_j\in\{0,1\}^s$, $1\le j\le J$, and set $\zeta_0=0$. In block $j$ change the free waiting times at the retained nodes by $d(\zeta_j-\zeta_{j-1})/2$, compensating the total change at $u_0$. All waits stay positive. At its end $t_j$ we have
$\int_{1/2}^{t_j}G(q(t))\,\ud t=\lambda_*d\zeta_j/6$.
Round the cumulative count at $i$ to $\lfloor i q(i/(2N))\rfloor$ and use its increments as $a_i$. They are binary since $0\le q+tq'\le1$ almost everywhere. This preserves balance and incurs frequency error at most $1/i$. For $h=\min(1,T/2)$, on the last $\lfloor\sqrt N\rfloor$ rows of each block,
\[
 Y_i=\frac h i\sum_{l\le i}G(q_l),\qquad
 \nm{Y_i-y_j}_\infty=O(N^{-1/2}),\qquad
 y_j=c_j\zeta_j,\quad c_j=h\lambda_*d/(6t_j).
\]
Indeed the old sum vanishes, the normalized Riemann and rounding errors are $O(1/N)$ by Lipschitz continuity, and the time displacement is $O(N^{-1/2})$. These windows fit since $\Delta\sqrt N\to\infty$.

At the ideal points use the cardinal polynomials
\[
 c_j^{-s}\prod_{\ell=1}^s\big[v_{j,\ell}y_\ell+(1-v_{j,\ell})(y_0-y_\ell)\big].
\]
Their coefficient sums are at most $(2/c_j)^s=e^{O_T(s^3)}$. The lemma with $k=s^3$ supplies a combination $F$ realizing arbitrary signs times $e^{-C_T s^3}$ there. Choose $c_0$ small enough that this amplitude is at least $N^{-1/8}$.

Use static channels $a_i,1$, ignoring word content, and two initially zero banks with $D=I$, $Q=B_{\rm loc}=0$. In each update the first bank adds $h$ times the individual features of $q_i$ used in $G$. The second adds $h$ times the individual features of the averaged first bank combined with the coefficients of $G$. Its two inputs are therefore $0,Y_i$. Composition of the two coefficient rows costs at most one in absolute row sum. Read the second bank with half the coefficients of $F$ and subtract $hF(0)/2$ using the constant channel. The only nonzero logit is thus $hF(Y_i)/2$, within the prescribed parameter budget.

For any sufficiently large horizon take the last completed epoch, $n/4<N\le n/2$. Choose independent fair signs and generate the outcomes independently from this reader, fixing the initial symbol in the word experiment. On each window the first-symbol probability differs from $1/m$ in the prescribed direction by at least $cN^{-1/8}$, by the Lipschitz error and a lower bound on the softmax slope. Thresholding its empirical frequency gives error at most $2e^{-cN^{1/4}}$ per sign. Equation~\eqref{e:mi}, conditional on the known design and with zero divergence cost, gives regret $\Omega(J)$ in both experiments.
\end{proof}

\smallhead{A fixed period is different.}
For any fixed period $p$ one may even use arbitrary bounded lookups indexed by $(x_i,i\bmod p)$ and retain the cubic logarithmic upper bound. Apply the block proof on this enlarged alphabet, with allowed edges $(x,r)\to(y,r+1\bmod p)$ carrying the original softmax probabilities. Every allowed entry is uniformly positive. These matrices are irreducible, so eigenvalue one is simple even for periodic chains. Compactness again bounds both inverses defining the invariant law and the Poisson solution, including their derivatives. Use only allowed edges in likelihoods and martingale ratios, with all other entries identically zero. The path comparison concerns the enlarged token counts, and the proof of Lemma~\ref{l:tail} requires no mixing estimate. Each word has exactly one phase path. Thus a binary signal can change the rate, but a fixed periodic clock cannot. The construction does not decide the case of an irrational sinusoid.

\smallhead{Other activations.}
The upper bounds of Theorem~\ref{t:main} hold with any fixed real analytic activation $\phi$ satisfying $|\phi(v)|\le C_\phi(1+|v|)$, including exact GELU, SiLU and sigmoid. Indeed convex averaging and the row bounds give $1+R_{j+1}\le(1+C h_j)(1+R_j)$ for the maximum real state norm at layer $j$, hence $1+R_j\le(1+M_0)e^{CT}$. All real preactivations lie in a fixed compact interval. On a common complex neighborhood of that interval the activation and its first two derivatives are bounded, as needed in Lemmas~\ref{l:analytic} and~\ref{l:bv}. The one-layer analytic approximation uses the same compactness. Constants may depend on $\phi$. The interpolation lower bounds here use $\tanh$.

\section{Finite diagnostics}
We give finite checks of the arguments. None estimates a minimax exponent. The supplementary code and tables specify the algorithms and additional comparisons.

\smallhead{Normalizing a likelihood envelope.}
For binary symbols $\pm1$, initial symbol $+1$, use signed prefix mean $q_i$ and
\[
 \log\frac{p(+1)}{p(-1)}
 =a x_i+b\tanh\left(i^{-1}\sum_{j\le i}\tanh(q_j)\right),\qquad
 a,b\in\{-4,-2,0,2,4\}.
\]
Two uniform updates suffice. Enumerate all $2^k$ response strings and take the largest product of probabilities among these 25 laws at each string. After normalizing and factoring this joint law back into conditionals, the log ratio to the pointwise best law differed from $\log S$ by at most $5\cdot10^{-15}$ in the runs below.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Predictions & Strings & $S$ & $\log S$\\
\midrule
4 & 16 & 4.33627 &1.46701\\
8 & 256 &5.97468 &1.78753\\
12 &4,096 &7.27021 &1.98379\\
16 &65,536 &8.18143 &2.10187\\
\bottomrule
\end{tabular}
\end{center}
The model class in this test is finite, so this particular experiment has an absolute upper bound of $\log 25$ on regret.

\smallhead{Cost of the auxiliary law.}
In the binary construction take $\xi=0$, initial symbol one and endpoint $v(\log n)=0.60$. Backward integration in log time gives the independent sampling probabilities. For each sampled word sum the conditional divergences to the actual reader. We used 128 paths per horizon at seed 3408. We also propagated the count distribution and its first two accumulated-charge moments by a deterministic recursion, adding the current divergence before each branch.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Sample mean & Std.\ error & Recursion & Recursion $-2\log n$\\
\midrule
256    &9.416&.494&9.661&$-1.429$\\
1,024  &12.548&.518&12.446&$-1.417$\\
4,096  &16.210&.810&15.225&$-1.410$\\
16,384 &18.570&.873&18.001&$-1.407$\\
65,536 &20.563&1.013&20.775&$-1.406$\\
\bottomrule
\end{tabular}
\end{center}
On the last two rows the recursion drops paths outside a band of radius $6\sqrt i+1$ around the mean count after $i$ independent draws. The missing mass is at most $2ne^{-72}$ by Hoeffding and a union bound. The one-row charge is at most five nats, giving truncation error at most $10n^2e^{-72}$ in the mean, separately from roundoff.

There is a useful independent check. In this example $p'(q)>1.6$ on $[.5,.6]$, so $v(\log i)-.5=O((i/n)^{.6})$. Monotonicity makes the sum-integral error bounded by a constant before dividing by $i$. Consequently the squared frequency discrepancy has expectation
\[
 1/(4i)+O(i^{-2}+(i/n)^{1.2}/i)
\]
by independence, and its absolute third moment is $O(i^{-3/2})$ by bounded-sum concentration. The quadratic coefficient of conditional divergence about the target frequency is $\frac12 p(1-p)f'^2=8+O((i/n)^{.6})$, with bounded third derivative. Summation gives the mean $2\log n+O(1)$ for this example. The finite tests do not simulate the many-message periodic construction.

\smallhead{Two periods realized with bounded features.}
As a supplementary test we fitted a bank of 128 fixed affine $\tanh$ units by least squares to log probabilities for a variant with stronger radial attraction in Lemma~\ref{l:annulus}. The planar field in this test has radial velocity $0.25r(1-(r/0.045)^2)$, with angular speed chosen separately. A numerical radial return map gave periods $4.18879015$ and $3.86657552$ in log time at speed settings $1.5$ and approximately $1.625$. Separate integration in time returned within $4\cdot10^{-14}$ of each starting point in frequency coordinates. The largest feature input row norm was $46.32$ rounded up, and the largest single marginal output row norm was below $47$. The joint logits add the two marginal maps. These figures refer to the frequency dynamics alone.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\node[navy] at (2.35,4.55) {Returns at one phase of A};
\draw[graytext!22] (0,0) rectangle (4.7,4);
\foreach \y/\v in {0/0,2/0.5,4/1}{\draw[graytext!25] (0,\y)--(4.7,\y);\node[left,graytext]at(0,\y){$\v$};}
\fill[pine!9] (0,.48) rectangle (4.7,1.52);
\foreach \x/\v in {.15/1,2.15/6,4.55/12}{\node[below,graytext]at(\x,0){$\v$};}
\node at(2.35,-.7){Visit number};
\node[rotate=90]at(-.84,2){Phase of B};

\fill[pine] (0.15000,0.58500) circle (2.1pt);
\fill[pine] (0.55000,0.91833) circle (2.1pt);
\fill[pine] (0.95000,1.25167) circle (2.1pt);
\fill[navy] (1.35000,1.58500) circle (2.1pt);
\fill[navy] (1.75000,1.91833) circle (2.1pt);
\fill[navy] (2.15000,2.25167) circle (2.1pt);
\fill[navy] (2.55000,2.58500) circle (2.1pt);
\fill[navy] (2.95000,2.91833) circle (2.1pt);
\fill[navy] (3.35000,3.25167) circle (2.1pt);
\fill[navy] (3.75000,3.58500) circle (2.1pt);
\fill[navy] (4.15000,3.91833) circle (2.1pt);
\fill[navy] (4.55000,0.25167) circle (2.1pt);

\end{scope}
\begin{scope}[xshift=7.1cm]
\node[navy]at (2.35,4.55) {Pairs of frequencies};
\draw[graytext!22](0,0) rectangle (4.7,4);
\foreach \v in {0.30,0.33,0.36}{
\draw[graytext!15] (0,{40*(\v-0.285)})--(4.7,{40*(\v-0.285)});
\node[left,graytext]at(0,{40*(\v-0.285)}){\v};
\node[below,graytext]at({47*(\v-0.285)},0){\v};}
\node at(2.35,-.7){Frequency $v_{A,1}$};
\node[rotate=90]at(-1,2){Frequency $v_{B,1}$};

\fill[graytext!34] (3.67034,0.50243) circle (1pt);
\fill[graytext!34] (3.67034,0.14812) circle (1pt);
\fill[graytext!34] (3.67034,0.27216) circle (1pt);
\fill[graytext!34] (3.67034,0.84130) circle (1pt);
\fill[graytext!34] (3.67034,1.70306) circle (1pt);
\fill[graytext!34] (3.67034,2.62652) circle (1pt);
\fill[graytext!34] (3.67034,3.36423) circle (1pt);
\fill[graytext!34] (3.67034,3.71854) circle (1pt);
\fill[graytext!34] (3.67034,3.59451) circle (1pt);
\fill[graytext!34] (3.45046,0.36200) circle (1pt);
\fill[graytext!34] (3.45046,0.13351) circle (1pt);
\fill[graytext!34] (3.45046,0.38728) circle (1pt);
\fill[graytext!34] (3.45046,1.05531) circle (1pt);
\fill[graytext!34] (3.45046,1.95861) circle (1pt);
\fill[graytext!34] (3.45046,2.85513) circle (1pt);
\fill[graytext!34] (3.45046,3.50466) circle (1pt);
\fill[graytext!34] (3.45046,3.73316) circle (1pt);
\fill[graytext!34] (3.45046,3.47939) circle (1pt);
\fill[graytext!34] (3.21027,0.25335) circle (1pt);
\fill[graytext!34] (3.21027,0.15529) circle (1pt);
\fill[graytext!34] (3.21027,0.53366) circle (1pt);
\fill[graytext!34] (3.21027,1.28707) circle (1pt);
\fill[graytext!34] (3.21027,2.21365) circle (1pt);
\fill[graytext!34] (3.21027,3.06511) circle (1pt);
\fill[graytext!34] (3.21027,3.61332) circle (1pt);
\fill[graytext!34] (3.21027,3.71137) circle (1pt);
\fill[graytext!34] (3.21027,3.33301) circle (1pt);
\fill[graytext!34] (2.95389,0.61446) circle (1pt);
\fill[graytext!34] (2.95389,0.17867) circle (1pt);
\fill[graytext!34] (2.95389,0.21303) circle (1pt);
\fill[graytext!34] (2.95389,0.70835) circle (1pt);
\fill[graytext!34] (2.95389,1.53190) circle (1pt);
\fill[graytext!34] (2.95389,2.46302) circle (1pt);
\fill[graytext!34] (2.95389,3.25220) circle (1pt);
\fill[graytext!34] (2.95389,3.68800) circle (1pt);
\fill[graytext!34] (2.95389,3.65364) circle (1pt);
\fill[graytext!34] (2.68576,0.45404) circle (1pt);
\fill[graytext!34] (2.68576,0.13947) circle (1pt);
\fill[graytext!34] (2.68576,0.30556) circle (1pt);
\fill[graytext!34] (2.68576,0.90781) circle (1pt);
\fill[graytext!34] (2.68576,1.78485) circle (1pt);
\fill[graytext!34] (2.68576,2.70167) circle (1pt);
\fill[graytext!34] (2.68576,3.41262) circle (1pt);
\fill[graytext!34] (2.68576,3.72720) circle (1pt);
\fill[graytext!34] (2.68576,3.56111) circle (1pt);
\fill[graytext!34] (2.41050,0.32354) circle (1pt);
\fill[graytext!34] (2.41050,0.13654) circle (1pt);
\fill[graytext!34] (2.41050,0.43100) circle (1pt);
\fill[graytext!34] (2.41050,1.12800) circle (1pt);
\fill[graytext!34] (2.41050,2.04080) circle (1pt);
\fill[graytext!34] (2.41050,2.92480) circle (1pt);
\fill[graytext!34] (2.41050,3.54313) circle (1pt);
\fill[graytext!34] (2.41050,3.73012) circle (1pt);
\fill[graytext!34] (2.41050,3.43567) circle (1pt);
\fill[graytext!34] (2.13284,0.22558) circle (1pt);
\fill[graytext!34] (2.13284,0.16995) circle (1pt);
\fill[graytext!34] (2.13284,0.58682) circle (1pt);
\fill[graytext!34] (2.13284,1.36449) circle (1pt);
\fill[graytext!34] (2.13284,2.29457) circle (1pt);
\fill[graytext!34] (2.13284,3.12787) circle (1pt);
\fill[graytext!34] (2.13284,3.64109) circle (1pt);
\fill[graytext!34] (2.13284,3.69671) circle (1pt);
\fill[graytext!34] (2.13284,3.27984) circle (1pt);
\fill[graytext!34] (1.85757,0.55988) circle (1pt);
\fill[graytext!34] (1.85757,0.16216) circle (1pt);
\fill[graytext!34] (1.85757,0.23902) circle (1pt);
\fill[graytext!34] (1.85757,0.76987) circle (1pt);
\fill[graytext!34] (1.85757,1.61247) circle (1pt);
\fill[graytext!34] (1.85757,2.54105) circle (1pt);
\fill[graytext!34] (1.85757,3.30678) circle (1pt);
\fill[graytext!34] (1.85757,3.70451) circle (1pt);
\fill[graytext!34] (1.85757,3.62764) circle (1pt);
\fill[graytext!34] (1.58944,0.40874) circle (1pt);
\fill[graytext!34] (1.58944,0.13456) circle (1pt);
\fill[graytext!34] (1.58944,0.34235) circle (1pt);
\fill[graytext!34] (1.58944,0.97645) circle (1pt);
\fill[graytext!34] (1.58944,1.86695) circle (1pt);
\fill[graytext!34] (1.58944,2.77523) circle (1pt);
\fill[graytext!34] (1.58944,3.45793) circle (1pt);
\fill[graytext!34] (1.58944,3.73211) circle (1pt);
\fill[graytext!34] (1.58944,3.52431) circle (1pt);
\fill[graytext!34] (1.33307,0.28843) circle (1pt);
\fill[graytext!34] (1.33307,0.14333) circle (1pt);
\fill[graytext!34] (1.33307,0.47786) circle (1pt);
\fill[graytext!34] (1.33307,1.20238) circle (1pt);
\fill[graytext!34] (1.33307,2.12276) circle (1pt);
\fill[graytext!34] (1.33307,2.99239) circle (1pt);
\fill[graytext!34] (1.33307,3.57824) circle (1pt);
\fill[graytext!34] (1.33307,3.72334) circle (1pt);
\fill[graytext!34] (1.33307,3.38881) circle (1pt);
\fill[graytext!34] (1.09287,0.20138) circle (1pt);
\fill[graytext!34] (1.09287,0.18830) circle (1pt);
\fill[graytext!34] (1.09287,0.64279) circle (1pt);
\fill[graytext!34] (1.09287,1.44309) circle (1pt);
\fill[graytext!34] (1.09287,2.37475) circle (1pt);
\fill[graytext!34] (1.09287,3.18813) circle (1pt);
\fill[graytext!34] (1.09287,3.66529) circle (1pt);
\fill[graytext!34] (1.09287,3.67837) circle (1pt);
\fill[graytext!34] (0.87299,0.50817) circle (1pt);
\fill[graytext!34] (0.87299,0.14935) circle (1pt);
\fill[graytext!34] (0.87299,0.26855) circle (1pt);
\fill[graytext!34] (0.87299,0.83383) circle (1pt);
\fill[graytext!34] (0.87299,1.69371) circle (1pt);
\fill[graytext!34] (0.87299,2.61781) circle (1pt);
\fill[graytext!34] (0.87299,3.35850) circle (1pt);
\fill[graytext!34] (0.87299,3.71731) circle (1pt);
\fill[graytext!34] (0.87299,3.59811) circle (1pt);
\fill[pine] (3.67034,3.02536) circle (2pt);
\fill[pine] (3.67034,2.16361) circle (2pt);
\fill[pine] (3.67034,1.24015) circle (2pt);
\fill[pine] (3.45046,2.81136) circle (2pt);
\fill[pine] (3.45046,1.90806) circle (2pt);
\fill[pine] (3.45046,1.01153) circle (2pt);
\fill[pine] (3.21027,2.57960) circle (2pt);
\fill[pine] (3.21027,1.65302) circle (2pt);
\fill[pine] (3.21027,0.80156) circle (2pt);
\fill[pine] (2.95389,2.33477) circle (2pt);
\fill[pine] (2.95389,1.40365) circle (2pt);
\fill[pine] (2.95389,3.15832) circle (2pt);
\fill[pine] (2.68576,2.08182) circle (2pt);
\fill[pine] (2.68576,1.16499) circle (2pt);
\fill[pine] (2.68576,2.95886) circle (2pt);
\fill[pine] (2.41050,1.82587) circle (2pt);
\fill[pine] (2.41050,0.94187) circle (2pt);
\fill[pine] (2.41050,2.73866) circle (2pt);
\fill[pine] (2.13284,1.57209) circle (2pt);
\fill[pine] (2.13284,0.73880) circle (2pt);
\fill[pine] (2.13284,2.50218) circle (2pt);
\fill[pine] (1.85757,1.32562) circle (2pt);
\fill[pine] (1.85757,3.09679) circle (2pt);
\fill[pine] (1.85757,2.25419) circle (2pt);
\fill[pine] (1.58944,1.09144) circle (2pt);
\fill[pine] (1.58944,2.89021) circle (2pt);
\fill[pine] (1.58944,1.99972) circle (2pt);
\fill[pine] (1.33307,0.87428) circle (2pt);
\fill[pine] (1.33307,2.66429) circle (2pt);
\fill[pine] (1.33307,1.74390) circle (2pt);
\fill[pine] (1.09287,0.67854) circle (2pt);
\fill[pine] (1.09287,3.22387) circle (2pt);
\fill[pine] (1.09287,2.42358) circle (2pt);
\fill[pine] (1.09287,1.49192) circle (2pt);
\fill[pine] (0.87299,3.03284) circle (2pt);
\fill[pine] (0.87299,2.17295) circle (2pt);
\fill[pine] (0.87299,1.24886) circle (2pt);

\end{scope}
\end{tikzpicture}
\caption{Two fitted periodic solutions with $T_A/T_B$ near $13/12$. Left, phase of B at successive returns to one phase of A. The shaded band selects a monotone arc of B. Right, 144 visits at twelve phases of A give 37 selected pairs (larger green points). The plotted values are deterministic frequencies. No generated word of this length was sampled.}\label{fig:visits}
\end{figure}

Figure~\ref{fig:visits} gives the resulting finite design. The minimum gaps in the first coordinate between selected rows and in the second coordinate within selected rows were $0.00467$ and $0.02000$ or larger. Twelve full turns of A in this example multiply the physical token index by about $10^{21.83}$. Thus even this modest numerical design illustrates how far the asymptotic construction can be from a useful finite context. The test evaluates the differential equations and does not implement message decoding or certify the analytical estimates.

\smallhead{Checks of the new constructions.}
For a five-step binary block, a restricted list of three rational curves gave 7,260 bets. All joint laws normalized exactly over 32 outcomes and the partial-sum inequalities held. This checks the betting rule on a small list. In the binary geometric construction, a grid of 25,920 points on the ideal tube gave a smallest sampled singular value above $.0077$ and a largest sampled velocity derivative norm below $.00055$. The section equations were checked through $k=1024$. The geometric checks precede neural approximation. For the growing-gain construction we enumerated all binary suffixes of lengths $4,6,8,10,12$ with $T=5$ and $M=8\lceil8\log(2n)\rceil$. The mean improvement of the hindsight reader over a fair coin ranged from $.02750$ to $.05248$ nats per row. The compressed simulation agreed with dense layers at lengths four and six within $10^{-13}$. They give no estimate of the horizon at which the lower bound would be observable.
\section{Prior work and unresolved questions}

\smallhead{The nearest dynamical precedent.}
Blumer et al.~\cite{blumer} analyze the asymptotic behavior of autoregressive transformers. Their work includes three-token nonconvergence, frozen-history stationary averaging and a measure-valued evolution for generation with more elaborate layers. They prove convergence above a model-dependent temperature threshold. The stationary-distribution idea and logarithmic evolution of empirical token frequencies are precedents. We use a shorter time interval after an arbitrary prefix, allow nonconvergence and control the likelihood envelope over the whole bounded class. Arbitrary temperature changes that violate the fixed logit bound would affect our constants. Their richer class includes architectural operations outside our theorem.

\smallhead{Urns and periodicity.}
Reinforced processes and stochastic approximation have a large literature \cite{pem,ben,ren,costa}. Franchini \cite{fr} gives the path equation and inverse trajectory interpretation for the Hill--Lane--Sudderth urn. Oscillatory behavior is also established in logit dynamics \cite{ho}. These facts alone supply neither a finite logarithmic divergence budget nor a packing with many reliably decoded messages. We use the variable period to make row-wise interpolation well conditioned on an observed time interval. Polynomial reproduction with $\tanh$ units has established approximation-theoretic precedents \cite{deryck}.

\smallhead{Coding.}
Normalized maximum likelihood, side information, misspecification and sequential entropy are established tools \cite{sh,wgs,liu,fp,jia}. The upper proof groups models by an analytic one-dimensional curve. Even after this grouping a fixed group can contain different history-dependent prediction rules. The bounded-variation decomposition controls the sum of their pointwise maxima, which could be much larger than the likelihood of any fixed rule. A bound on the probability of typical behavior for each fixed model would leave that sum uncontrolled.

\smallhead{What the theorem leaves open.}
The rational learner is still quasi-polynomial. A polynomial-time learner with the same guarantee would be useful. The binary two-layer rate, the ternary one-layer rate and the exact dependence on growing parameter budgets remain unresolved. A prescribed position signal may leave the rate unchanged or increase it substantially. Local attention and unbounded residual time are outside the proof. The result concerns worst-case competitive log loss. A highly predictable comparator class can still have large absolute loss on real data.


\begin{thebibliography}{99}\small
\bibitem{ben} M. Bena\"im, S. J. Schreiber and P. Tarr\`es. Generalized urn models of evolutionary processes. \arx{math/0407129}.
\bibitem{blumer} K. Blumer, D.-C. Juan, J. Kleinberg, R. Kumar, C. Rashtchian and A. Tomkins. Asymptotic behavior of transformers. \arx{2610.19358}.
\bibitem{costa} M. Costa and J. Jordan. Phase transitions in non-linear urns with interacting types. \arx{2006.02685}.
\bibitem{deryck} T. De Ryck, S. Lanthaler and S. Mishra. On the approximation of functions by tanh neural networks. \arx{2104.08938}.
\bibitem{fp} M. Feder and Y. Polyanskiy. \href{https://proceedings.mlr.press/v134/feder21a.html}{Sequential prediction under log-loss and misspecification}. COLT, 2021.
\bibitem{fr} S. Franchini. The urn of Hill, Lane and Sudderth. \arx{2506.20826}.
\bibitem{ho} C. H. Hommes and M. I. Ochea. \href{https://www.sciencedirect.com/science/article/pii/S089982561100100X}{Multiple equilibria and limit cycles in evolutionary games with logit dynamics}. Games and Economic Behavior.
\bibitem{jia} Z. Jia, Y. Polyanskiy and A. Rakhlin. On the minimax regret of sequential probability assignment via square-root entropy. \arx{2503.17823}.
\bibitem{liu} Z. Liu, I. Attias and D. M. Roy. Sequential probability assignment with contexts. Minimax regret, contextual Shtarkov sums, and contextual normalized maximum likelihood. \arx{2410.03849}.
\bibitem{pem} R. Pemantle. \href{https://www.maths.dur.ac.uk/symposia/085/Talks/pemantle.pdf}{A survey of random processes with reinforcement}. Probability Surveys, 2007.
\bibitem{ren} H. Renlund. Generalized P\'olya urns via stochastic approximation. \arx{1002.3716}.
\bibitem{sh} Y. M. Shtarkov. Universal sequential coding of single messages. Problems of Information Transmission, 1987.
\bibitem{wgs} C. Wu, A. Grama and W. Szpankowski. \href{https://changlongwu1993.github.io/papers/fnt26.pdf}{Online universal learning from information-theoretic perspective}. Survey manuscript, 2026.
\bibitem{kt} K. Khanin and A. Teplinsky. Herman's theory revisited. Theorem 1. \arx{0707.0075}.
\bibitem{prev} K. Tyagi. What a second causal layer can read. Storage and online regret for one repeated update. Companion manuscript, January 2027, Section 9.
\end{thebibliography}
\end{document}